\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Polylogarithmic Multi-Server PIR with and without Preprocessing},pdfauthor={Guy Zyskind}}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\F}{\mathbb F_2}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont Polylogarithmic Multi-Server PIR\\[2pt]with and without Preprocessing}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.1em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}

\begin{abstract}
Can private information retrieval with polylogarithmic communication
be answered in the time of a scan? For every fixed $p\ge2$ we give
a one-round protocol for $N$ database bits with perfect correctness
and perfect privacy against any $p-1$ servers. Upload, download,
randomness and client time are polynomial in $\log N$.

Fix $0<\epsilon,\tau\le1$. With $O(N^\tau)$ auxiliary bits
each server answers up to $N^{\tau/(6(p+1))}$ independent requests
in one sequential read of the original database, using $O(N)$
operations on words of $\Theta(\log N)$ bits. With random access
the bound is $N^\nu$, where
$\nu=\min\{\tau/12,1/(6(p+1))\}$.
One sequential read of an $O(N)$-bit linear encoding answers
the latter batch in $O(N/\log N)$ word operations. With polynomial
preprocessing the server answers one request in $O(N^\epsilon)$
online time, including nonadaptive probe address generation.
All implementations return the same binary linear answer per request.

A second choice of queries retains the three scan bounds and gives
$2^{O(\log N/\log\log N)}$ bit operations for a unit answer. A
separate packed scan uses $O(N/\log\log N)$ word operations on the
original database with $N^{o(1)}$ temporary bits. With two servers
this last protocol sends $O(\log^{24.572} N)$ bits and receives
$O(\log^{6.523} N)$ bits in total per request.

We combine Bogner's masks with ordered products. Splitting the
address into $p+1$ parts guarantees two parts with a common owner
in each summand. We separate their contributions and apply a
binary matrix multiplication circuit based on Lee's weight
restrictions. This also gives perfect XOR distributed point
functions under the $Q^2$ condition. Three holders can privately share
and output the XOR of $N^{1/24}$ weighted points in $O(N)$
word operations each, with privacy against one holder.

\end{abstract}
\endgroup

\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai}
The author proposed combining Bogner's masks with his earlier
PIR constructions to obtain polylogarithmic communication and
nearly linear server time without preprocessing. He asked how
the method would affect distributed point functions, requested
independent checks of the scan argument and directed the search
for smaller communication exponents.

OpenAI's Codex developed the coefficient test, the ordered
computations and the binary circuit. It found the repeated-owner
argument and the encoding of sparse subsequences, and wrote
the proofs and finite checks. Independent Codex sessions identified
a decoding ambiguity for deferred servers and checked the revised
labels, interval arguments and batch bounds. Codex used Lean to
verify the identities in Appendix~\ref{app:lean}.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

A client wants one bit of an $N$-bit database replicated at $p$
servers. Can the client send and receive only polylogarithmically
many bits while each server answers in a single scan? Can the same
queries be answered faster if the servers prepare an encoding of
the database? We answer both questions for every fixed $p\ge2$.
Throughout, retrieval is exact for every random tape. Any $p-1$
servers see a joint query distribution independent of the target.
The servers receive their queries simultaneously and do not
communicate with one another.

Write $n=\max(4,\ceil{\log N})$ and take logarithms to base two.
Bogner~\cite[Theorem~1]{B} gives two-server communication
$O(n^6\log^4 n)$ and leaves local computation unbounded.
Zyskind~\cite[Theorem~1.1 and Appendix~A]{Z} achieves
$2^{O_{p,\epsilon}((\log n)^2)}$ communication with
$O_{p,\epsilon}(N^{1+\epsilon})$ server time for each fixed
$\epsilon>0$, and a single nearly linear bound for two servers.
With polynomial preprocessing, Zyskind~\cite[Theorem~1.1]{D}
achieves $O_{p,\epsilon}(N^\epsilon)$ online time with communication
and client time $2^{O_{p,\epsilon}((\log n)^2)}$.
The separate two-server construction of~\cite[Theorem~1.2]{D}
uses a query independent of $\epsilon$ and quantifies the storage
exponent as $\epsilon$ decreases. Here the query can depend on
$\epsilon$. For each fixed choice of parameters we reduce the
communication bound of~\cite{Z,D} to a polynomial in $n$. Bogner's two-server communication exponent
remains smaller.

Related results optimize different aspects of retrieval.
Li~\cite[Theorem~1.3]{Li} achieves $N^{o(1)}$ unit-answer time
for every fixed $p\ge3$ with $2^{O_p((\log n)^2)}$ communication.
Liu~\cite{Liu} obtains $O_{p,\epsilon}(n)$ upload with
$O_{p,\epsilon}(N^\epsilon)$ download. Jo~\cite{Jo} obtains
$O_\epsilon(N^\epsilon)$ work with linear storage, with a number
of servers depending on $\epsilon$ and privacy against one server.

\begin{theorem}\label{thm:fast}
Fix $p\ge2$, $0<\epsilon,\tau\le1$. There is a one-round protocol
in the above model with total upload, total download, client time
and randomness each $n^{O_{p,\epsilon,\tau}(1)}$. Each server can
compute the same reply from any of the following representations.
\begin{enumerate}
\item On the original database, the server uses one sequential
read, $O(N)$ operations on $\Theta(\log N)$-bit words and
$O(N^\tau)$ auxiliary bits. There is also an implementation
using $N\,n^{O(1)}$ bit operations.
\item With $O(N)$ bits of binary linear storage and $O(N)$ word
operations for preprocessing, the server uses $O(N/\log N)$ word
operations and $O(N^\tau)$ auxiliary bits.
\item With deterministic polynomial preprocessing, each server
holds the same $N^{O(1)}$-bit binary linear encoding. Online time
is $O(N^\epsilon)$, including address generation, with nonadaptive
bit probes and a fixed XOR circuit on the probed bits.
\end{enumerate}
The word and auxiliary space bounds in the first two cases hold
for a batch of independent requests. In case 1 a sequential read
allows $q\le N^{\tau/(6(p+1))}$ requests. With random access in
case 1, or one sequential read in case 2, the range is
\[
                    q\le N^{\min\{\tau/12,\,1/(6(p+1))\}}.
\]
Communication and client bounds are per request. Constants and
polynomial degrees may depend on $p,\epsilon,\tau$. Case 3 assumes
random access with $O_{p,\epsilon,\tau}(n)$-bit addresses.
\end{theorem}

Sections~\ref{sec:fast}--\ref{sec:linear} first prove the result
with a smaller, unspecified positive batch exponent, using an
interval argument. Appendix~\ref{sec:generalbatch} proves the
displayed exponents by modifying the preliminary reductions.
It uses $p+1$ address parts to find two with the same owner in
each term. This fixes a large pair of matrix dimensions in advance
of all later reductions. For example, with $O(N^{2/3})$ auxiliary
bits one read of the encoding answers $N^{1/18}$ requests at two
servers and $N^{1/24}$ at three. These are asymptotic bounds with
large hidden constants. Reading a packed database alone takes
$\Theta(N/\log N)$ word operations.

\pa{A common answer function}
For every query $q_i$ and record address $z$ define a binary vector
$A_i(q_i,z)$. Server $i$ returns $\sum_z x_z A_i(q_i,z)$ for database
$x$. The client computes vectors $c_i$ from its target and coins.
For every $\alpha,z$ and every choice of coins we will have
\begin{equation}\label{eq:goal}
          [z=\alpha]=\sum_{i=1}^p\langle c_i,A_i(q_i,z)\rangle.
\end{equation}
We call $A_i$ the unit answer at $z$. All three algorithms compute the same linear combination of unit answers.

\pa{Proof idea}
Share a unit vector for each block of the target. Expanding the
product of the corresponding equality tests gives a sum of products
of local bits. Two-server identities turn each product into a sum
of local words with client weights. The difficulty is to avoid
listing all the terms. We first keep the incoming positions in order,
then pack the remaining sparse lists. A majority polynomial handles
many pairs of incoming factors at once. Almost all of its choices
are forced. A Laurent polynomial identity lets us test the
coefficient shifts of all the masks in one pass by a single sum.

After interpolation, summing local choices becomes evaluation on
trees. The result is a short list of products whose factors each
depend on a bounded set of record blocks. Preprocessing tabulates
the database inner product with all possible such products.
Without preprocessing we exploit a second property. Ordered
reductions allow only a few pairs of intervals to occur together
in a factor. This gives a choice of row and column bits that
separates the product. We use fast rectangular multiplication to
sum the products across many records. A special circuit and a
parallel evaluation on disjoint pieces of the database give the
linear word count.

\pa{Single records and explicit communication}
When only one address is needed, batching across records cannot
supply a speedup. We give a second protocol for this purpose.
It uses different parameters and a computation that generates a
single term in order and merges all paths with the same state.

\begin{theorem}\label{thm:pir}
For each fixed $p\ge2$ there is a binary PIR protocol satisfying
\eqref{eq:goal} with total upload, total download, randomness and
client time each $n^{O_p(1)}$. A single unit answer takes
$2^{O_p(n/\log n)}$ bit operations.
\end{theorem}

Appendices~\ref{sec:early}--\ref{sec:assembly} prove this bound.
We can also evaluate many addresses at once for this protocol.
The key is to group paths by the order in which they read
intervals of the address. Once the states at changes of interval
are fixed, the path sum separates across two intervals. Restricting
some initial reductions to low address bits lets us keep adjacent
database bits in one word.

Theorem~\ref{thm:packed} in Appendix~\ref{sec:orderedscan}
gives a single sequential read of the packed database using
$O_p(N/\log n)$ word operations and $2^{O_p(n/\log n)}$
auxiliary bits. For two servers the simultaneous bounds are
$O(n^{24.572})$ upload and $O(n^{6.523})$ download. There is a separate
$O(n^{37})$, $O(n^6)$ choice. These exponents concern the second
protocol. Theorem~\ref{thm:fast} uses neither these exponents
nor the small-gap result imported in Appendix~\ref{sec:early}.

Section~\ref{sec:dpf} gives applications to distributed point
functions. Theorem~\ref{thm:allpoint} gives the explicit batch
sizes of Theorem~\ref{thm:fast} together with subpolynomial
unit-answer time for a different query family.
Corollary~\ref{cor:threeholders} applies this to three holders
with privacy against one. Theorem~\ref{thm:wide} gives a further two-server
variant with an explicit tradeoff between batch size and space.
With $O(N^{2/3})$ auxiliary bits it returns $N^{1/18}$ independent
answers per server in $O(N)$ word operations on the original database
with random access, or $O(N/n)$ in one sequential scan after
linear-size encoding. Its circuit also evaluates the XOR of many
weighted points. The exponents of the communication bounds for this
variant are larger. None of the explicit bounds implies a practical
saving at current database sizes.

\section{From a record to a product}\label{sec:setup}

All arithmetic on bits is over $\F$, with addition given by XOR.
Let $b$ be the block size and $t=\ceil{n/b}$. The main construction
uses a sufficiently large constant $b=b_0$. For the single-point
protocol we start with $b=\floor{\log n}$ and later vary the constant. Put $B=\ceil{\log n}$.
We use $B$ only as a size parameter, distinct from the subscripted
mask arrays below. Split each padded address
into $t$ blocks of $b$ bits. For each block $r$ the client gives
the $p$ servers shares sampled uniformly over $\F$ subject to having sum
equal to the $2^b$-bit unit vector at $\alpha_r$. Use independent
coins across blocks.
Denote these shares
by $a_{i,r}$. Then
\begin{equation}\label{eq:block}
 [z=\alpha]=\prod_{r=1}^t\sum_{i=1}^p a_{i,r}(z_r)
  =\sum_{\sigma\in[p]^t}\prod_{i=1}^p
                 \prod_{r:\sigma(r)=i} a_{i,r}(z_r).
\end{equation}
The client sends $pt2^b$ bits at this step. The $p^t$ choices of
$\sigma$ are public indices in expansions and are never transmitted.
Within a server, list its positions in increasing block order.

Fix $z,\sigma$. A \emph{word} is a list of names of local bits, valued
by multiplying the bits. Positions are distinct even when their names
coincide. The initial owner is server 1 and its word is its factor
in~\eqref{eq:block}. Visit servers $2,\ldots,p$ in order. In the main protocol a visit
may defer a short subsequence for insertion later. The single-point
protocol finishes each insertion before visiting the next server.
We describe a single insertion with old owner Alice and incoming
server Bob. The input is an Alice word of length at most $D$, polynomial
in $n$, times a Bob word of length at most $t$ drawn from a fixed local
dictionary, initially his original shares. We produce a sum of terms. Each term consists of one client
coefficient from a polynomial list and one new word for Alice or Bob.
Its owner becomes the old owner for the next insertion.

All names selected in a term depend only on the record, public
indices and choices in the expansion. They never depend on values of the shares.
The client can therefore prepare one query for every possible pair
of owners at every insertion, independently of $z,\sigma$ and the
choices of terms. We will use the same privacy argument each time. Conditional on
the preceding local histories, a fresh uniform mask on a binary
linear space is translated by a function of the two histories.
The translation belongs to the space. A coalition seeing one endpoint
therefore sees a uniform element, even given all preceding histories.
If it sees both endpoints it already knows the translation. Induction
from the original additive shares proves joint privacy.

\section{One fixed collection of masks}\label{sec:masks}

Let $y=(y_i)_{0\le i<m}$ list the old owner's available bits at
entry, and let $a=(a_i)_{0\le i<u}$ list the incoming server's
local input bits. Both lists are known to the client. Set
\[
             U(Z)=\sum_{i<m}y_i Z^i,\qquad
             W(T)=\sum_{i<u}a_i T^i.
\]
Choose a polynomial bound $L$ on the number of used mask bits along
a path in this insertion and on all word lengths before a terminal
output. Sections~\ref{sec:batch} and~\ref{sec:sizes} specify it without using the size
of the mask collection. Let $M$ be a power of two strictly above $mL$ (the least
one unless specified otherwise) and $Q$ the least power of two strictly above $uL$.
Set $E_*=(1+Q)L$. Alice's available slot names during the insertion
are
\[
   g_{e,i}=[Z^i]U^e,\quad 1\le e\le M,\quad 0\le i\le me .
\]
Bob's row names $\rho=(f,j)$ stand for
$w_\rho=[T^j]W^f$ with $1\le f\le E_*$ and $0\le j\le uf$.
Both lists include the original bits. Exponent zero always means
the constant polynomial one. Out-of-range coefficients vanish.

\subsection{A space from which the client can sample}

We adapt Bogner's polynomial masks~\cite[Sections~2--3]{B}.
An array has polynomial entries $P_r$ of degree at most $mr$ for
$0\le r\le M^2$ and $R_{r,k}$ of degree at most $m$ for
$0\le r<M^2,\ 0\le k\le mr$. Use the binary linear space given by
\begin{equation}\label{eq:space}
  P_0=0,\qquad \sum_{k=0}^{mr}Z^kR_{r,k}=P_{r+1},\qquad
  P_{eM}(Z)=P_e(Z^M)\quad(1\le e\le M).
\end{equation}
Define $V_y$ by $P_r=U^r$ and $R_{r,k}=U[Z^k]U^r$.
The sum $V_y+V_0$ belongs to the space by the Frobenius identity.
Here $V_0$ refers to the zero vector and has only $P_0=1$.
The description by linear equations suffices for uniform sampling
by binary elimination in polynomial time.

For each $\rho$, independently sample a uniform $B_\rho$ in this space.
Give Alice $B_\rho$ and give Bob $B_\rho+w_\rho(V_y+V_0)$.
Bob adds $w_\rho V_0$ locally to obtain $C_\rho=B_\rho+w_\rho V_y$.
For a slot $\lambda=(e,i)$ write $B_{\rho,\lambda}=[Z^i]P_e(B_\rho)$
and use analogous notation for $C$. Thus
\begin{equation}\label{eq:shift}
             C_{\rho,\lambda}=B_{\rho,\lambda}+w_\rho g_\lambda .
\end{equation}
The relations below hold for every array in~\eqref{eq:space}.
They do not require independent coordinates within a row.

\subsection{Turning a used mask bit into at most two slots}

For every $\rho,r,k$ define two representations of a polynomial,
\begin{align*}
 S_{\rho,r,k}(Z)&=R_{r,k}(B_\rho)+U(Z)[Z^k]P_r(B_\rho),\\
 \widehat S_{\rho,r,k}(Z,X)&=R_{r,k}(C_\rho)+X[Z^k]P_r(C_\rho).
\end{align*}
Substitution of $X=U(Z)$ cancels the two added terms, so
$\widehat S(Z,U)=S(Z)$. Alice can compute the first representation
and Bob can compute the second.

During an insertion a term has the form
\begin{equation}\label{eq:term}
             G\,P\,[Z^c]H(Z),\qquad 0\le c<M.
\end{equation}
Here $G$ is a word of Alice slots, $P$ is a product of incoming
factors, and $H$ is a product of the $S$ polynomials already selected.
Initially $H=1,c=0$. Its degree is at most $mL<M$. Reductions
on $G P$ may temporarily introduce raw mask bits $B_{\rho,\lambda}$.

\begin{lemma}\label{lem:absorb}
A raw mask bit in~\eqref{eq:term} can be removed at a cost of at
most two new Alice slots, one additional factor in $H$, and a new
coefficient index. There are polynomially many choices for this
replacement, whose sum equals the original term.
\end{lemma}
\begin{proof}
For $\lambda=(e,i)$, telescoping and~\eqref{eq:space} give
\begin{equation}\label{eq:tel}
   \sum_{r=0}^{eM-1}\sum_{k=0}^{mr}U^{eM-1-r} Z^k S_{\rho,r,k}
      =P_{eM}(B_\rho)=P_e(B_\rho)(Z^M).
\end{equation}
Indeed the inner sum without the leading power of $U$ is
$P_{r+1}(B_\rho)+UP_r(B_\rho)$. Multiply by $H$ and take the
coefficient of $Z^{Mi+c}$. The right side gives precisely
$B_{\rho,\lambda}[Z^c]H$ since $\deg H<M$.

Write $eM-1-r=v+Mw$ with $0\le v,w<M$. In characteristic two
$U^{v+Mw}=U^v(Z)U^w(Z^M)$. For each $r,k$, choose coefficients
$j,l$ of these two powers, emit $g_{v,j},g_{w,l}$ and set
\[
        H'=H S_{\rho,r,k},\qquad c'=Mi+c-k-j-Ml .
\]
Omit exponent-zero factors with index zero. Discard only public
structural zeros, such as indices outside a degree bound, throughout
the expansion. In particular, a slot stays in the stream even if it
evaluates to zero on the actual query. Keep only $0\le c'<M$,
since $\deg H'<M$ by the path bound. This is exactly the coefficient
expansion of the left side. Apply it one raw bit at a time.
\end{proof}

The two powers are extracted immediately. Only the $S$ factors count
toward the degree of $H$. This distinction keeps the required $M$
polynomial as the operation is repeated.

\subsection{Finishing on either side}\label{sec:end}

Perform these terminal tests in the stated order before each reduction.
If the old word is empty, Bob takes the whole incoming product as
his local expression $I$ below. This includes the case where both
words are empty, when $I=1$. Otherwise, if at most one incoming
factor remains, of the form $[T^j]W^f$
with $f\le L$, Alice outputs $G[Z^c]H$ in the coordinate with that
client weight. Use $(f,j)=(0,0)$ when no factor remains.
When neither condition applies, perform the prescribed reduction.
Whenever Bob has a local expression $I$ times
$[Z^c]H$, use
\begin{equation}\label{eq:finish}
 I[Z^c]H=\sum_{j=0}^L\sum_{v=0}^{mj}
          \big([Z^v]U^j\big)\, I[Z^{c-v}X^j]\widehat H .
\end{equation}
Here $\widehat H$ replaces each $S$ by $\widehat S$. Bob contributes
the second factor on the right to coordinate $(j,v)$. The client
knows the first factor. Each coefficient of $S$ is a sum of a local
bit and a product of two local bits. Each coefficient of $\widehat S$
is local to Bob. Hence extracting coefficients by choosing one term
per factor yields local words, with the client index kept separately.
In particular $c$ need never be sent to the client.

\section{Reducing pairs of indexed factors}\label{sec:late}

Write $s$ for the incoming length. Maintain Bob's factors as
$[T^j]W^f$ with $1\le f\le L$ and $0\le j\le uf$.
Initially $f=1$. At every pass first use the terminal tests of
Section~\ref{sec:end}. If neither applies put $q=\floor{s/2}$
and pair consecutive positions in list order. Carry a possible
unpaired last factor $F_0$ unchanged, setting $F_0=1$ if absent.
A pair is a single coefficient
\begin{equation}\label{eq:fuse}
 ([T^j]W^f)([T^{j'}]W^{f'})=[T^{j+Qj'}]W^{f+Q f'}.
\end{equation}
The low polynomial has degree below $Q$ and $W^{Q}(T)=W(T^Q)$.
The fused exponent is at most $E_*$. Whenever a correction returns
exponent zero, drop its factor if the coefficient index is zero
and discard the term otherwise. Concatenate the surviving lists
in group order, then append the unpaired factor if present.

\subsection{Two linear maps for a pair}\label{sec:maps}

For pair value $A=[T^b]W^E$ and an old word of $d$ slots,
define linear functionals $I,D$ on Boolean functions of $d$
formal bits by specifying their values on squarefree monomials.
Write $\ev_g$ for evaluation at the actual word. We require
\[
           I(1)=A,\qquad D=I+A\,\ev_g .
\]
The goal is that $I$ be computable on Bob's side, and that each
summand of $D$ cost at most one new incoming coefficient of exponent
at most $L$. The following unit-step expansion trades a larger
collection of rows for short counters.

For a selected old slot $\lambda$, use $X_{\lambda,0}=g_\lambda$,
$Y_{\lambda,0}=0$. For $1\le r\le E_*$ set
\[
 X_{\lambda,r}=\sum_{j=0}^{ur} B_{(r,j),\lambda}T^j,\qquad
 Y_{\lambda,r}=\sum_{j=0}^{ur} C_{(r,j),\lambda}T^j .
\]
These polynomials are in $T$. For all $r\ge0$ in range,
$Y_{\lambda,r}=X_{\lambda,r}+W^r g_\lambda$. Consequently
\begin{align}
 K_{\lambda,r}&=WY_{\lambda,r-1}+Y_{\lambda,r}
               =WX_{\lambda,r-1}+X_{\lambda,r} \quad(r\ge1),\label{eq:k}\\
 W^e g_\lambda&=\sum_{r=1}^e K_{\lambda,r}W^{e-r}
                     +X_{\lambda,e}\qquad(0\le e\le E_*).\label{eq:walk}
\end{align}
The second identity telescopes, including the case $e=0$.

Start with $e=E$ and read the selected slots of the monomial in
order. At a slot, a continuing summand of~\eqref{eq:walk} chooses
$r\in[1,e]$, emits $K_{\lambda,r}$ and decreases $e$ by $r$.
A stopping summand emits $X_{\lambda,e}$ and leaves all later
selected slots unchanged. Apply $[T^b]$ to the expansion. Define
$I$ by all paths that reach the end without stopping, including
the leftover $W^e$. Use the $Y$ expression in~\eqref{eq:k} on
these paths. For the empty monomial this gives $A$.

The other paths give $D$. Use the $X$ expression on the continuing
prefix. For each prefix slot select $X_{\lambda,r}$ or
$WX_{\lambda,r-1}$. Collect the explicit $W$ factors by counting
the second choices, say $a$ of them. Choose coefficients from all
$X$ factors, including the stopping factor $X_{\lambda,e}$, and
subtract their degrees from the target $b$, leaving $b'$.
The only incoming factor is $[T^{b'}]W^a$, with $a\le d$.
An $X_{\lambda,0}$ emits the old slot $g_\lambda$ at degree zero.
Every selected slot yields at most one raw mask bit or one old slot
before Lemma~\ref{lem:absorb}. A negative or out-of-range target
contributes zero.

Both maps read the indicated subsequence only once. For $I$,
each explicit $W$ can be expanded as a single selected coefficient,
as can each $Y$. At the end use the remaining coefficient of $W^e$.
For $D$ the stopping choice is required exactly once. The counters
for exponent, coefficient, number of explicit powers and stopping
status take $O(\log n)$ bits. The interleaving of $q$ such operations
is essential to the next step.

\subsection{Moving enough pairs at once}

For clarity we give the majority argument of
Bogner~\cite[Section~5]{B} for formal words with repeated slot names.
There is a multilinear polynomial $\Phi$ on $q$ words of length $d$
which gives $\prod_i g_i$ whenever strictly more than half the words
equal $g$. Its expansion can be generated by reading the $d$ slots
in order. Each monomial uses at most $d+q-1$ occurrences in total.

Indeed, on the first bits of the surviving words expand strict
majority in the following basis. For a subset of the surviving
indices, pair consecutive elements of the subset in increasing order
and leave a possible last singleton. The basis element is the product
of $z_i(1+z_j)$ over pairs and $z_i$ over a singleton. Its top
monomial is the subset itself and every other monomial is a proper
subset. For each chosen basis element discard all paired words for
the remaining slots, then recurse on the survivors. Return zero
with no survivors and one with a nonempty set at the end. A nonzero
basis element certifies disagreement in every discarded pair.
The strict majority therefore persists, proving correctness by
induction. On a surviving branch at most $q-1$ words are discarded
and at most one singleton is used per slot. Expanding the pair
factors proves the occurrence bound. Tables of basis coefficients
for up to $q$ surviving words can be built by binary elimination
in $2^{O(q)}$ time. Along a path the survivor mask, the current subset
and the choices in its pair factors take $O(q)$ bits.

Give pair $j$ the functionals $I_j,D_j$ of Section~\ref{sec:maps}
and value $A_j$. Then
\begin{align}
  G\prod_{j=1}^q A_j
  ={}&\left(\bigotimes_{j=1}^q I_j\right)\Phi \nonumber\\
   &+\sum_{\substack{J\subseteq[q]\\2|J|\ge q}}
       \left(\bigotimes_{j\in J}D_j\ \otimes\
       \bigotimes_{j\notin J} A_j\ev_g\right)\Phi .
          \label{eq:major}
\end{align}
To see this expand $\bigotimes I_j$ using $I_j=D_j+A_j\ev_g$.
The empty subset gives the left side. When $0<2|J|<q$, fixing
the other words to $g$ makes $\Phi$ constant in the remaining
words. These terms vanish since $D_j(1)=0$. The equality uses
characteristic two.

Multiply~\eqref{eq:major} by $F_0[Z^c]H$. The first term is a Bob
output by~\eqref{eq:finish}. In a correction, keep both original
factors for every $j\notin J$, emitting its selected old slots.
Each $j\in J$ contributes at most one low-exponent incoming factor
and a sequence of old slots or raw bits. For a single record apply
Lemma~\ref{lem:absorb} in the order of the occurrences, breaking
ties by the pair index. For the main protocol use the simultaneous
version in Section~\ref{sec:batch}. The new length is at most $2(d+q)$ and the
incoming count satisfies
\begin{equation}\label{eq:shrink}
       s'\le s-\ceil{q/2}\le (5/6)s\qquad(s\ge2).
\end{equation}
On the next pass only the \emph{low} exponents remain. In particular,
fused exponents never become inputs to a subsequent fusion.

\section{Doubly efficient retrieval}\label{sec:fast}

We first construct the polynomial-storage algorithm, leaving the batch size open. The main difficulty is to
generate a probe address from a query. Even a fast algorithm for a \emph{given}
record might consult all of its address bits. Tabulating arbitrary
functions of so many bits would cost too much.

We start with blocks of a large \emph{constant} size. After a bounded
number of reductions, each old slot still depends on a bounded number
of blocks. We fix the blocks on which the remaining incoming factors
depend, as in~\cite[Sections~5--6]{D}. The remaining reductions must
respect a stronger restriction. We will express an answer as a sum of
few products in which each factor is a function of just one initial
old slot. Three facts make this possible. We can pack even a sparse
list of incoming positions. The majority polynomial makes only a
few choices along an old word. Finally, we can remove the masks of a
whole pass with a single coefficient test.

Throughout this section $p$ is fixed. Choose a rational $0<\eta<1/4$
and an integer $b_0\ge2$, in that order. Both are constants. We will
track which estimates are uniform in them. We may take $n$ sufficiently
large depending on both. At the finitely many smaller lengths use
a fixed request for the whole database and local selection.

\subsection{A bounded number of preliminary reductions}\label{sec:prelim}

Use~\eqref{eq:block} with block size $b_0$ and $t=\ceil{n/b_0}$.
Allow public zero padding. The following steps are performed symbolically
for each $\sigma$. The client prepares the same dictionaries for all
$\sigma$ and all records. As before, a slot names a query bit or a
function of a single server's query. Its \emph{support} here is a
set of original record blocks determining its name, with all public
choices fixed. We charge for a superset of the blocks it actually uses.

\begin{lemma}\label{lem:prelim}
There are $2^{O_{p,\eta}(t)}$ summands after the preliminary reductions,
including all choices of $\sigma$. Each has one word of length at most
$t$ at an owner and at most one deferred list at each other server.
Every old slot has support of size at most $K=O_{p,\eta}(1)$.
Each deferred list is a subsequence of that server's original positions
of length at most $\eta t$. The masks for all summands together have
length polynomial in $n$ for fixed $p,\eta,b_0$.
\end{lemma}

\begin{proof}
Start with server 1 as owner. Visit servers $2,\ldots,p$ once each.
At a visit, if the incoming list has length $s\le\eta t$, defer it
and retain the current owner. If $s>\eta t$ and the old word is
empty, make the incoming word the new owner's word and finish this
visit. Otherwise group consecutive old slots in batches of at most
$K_0=\ceil{8/\eta}$, filling every batch except possibly the last.
For all sufficiently large $n$ the number $d'$ of batches is at most
$s/2$. Let $g_i$ be their products, $u_\ell$ the incoming bits and
$v_{\ell i}=b_{\ell i}+u_\ell g_i$. The old owner receives the pads
$b$ and the incoming server receives $v$.

Set $h=\floor{s/4}$. Since $s\ge d'+2h-2$, the one-mask formula
of~\cite[Lemma~2.2]{D} gives
\[
 (\prod_i g_i)\prod_{\ell=1}^s u_\ell
  = F(u,v)+\sum_{|J|\le s-h} c_J(g,b)\prod_{\ell\in J}u_\ell .
\]
Each of the $2^{O(s)}$ listed terms of $F$ uses exactly one
$u_\ell$ or $v_{\ell i}$ per position. For completeness, a single
batch at accuracy $k$ uses the squarefree majority polynomial on
$2k-1$ variables, replacing a monomial on $A$ by
$\prod_{\ell\in A}v_{\ell i}\prod_{\ell\notin A}u_\ell$.
After substitution the coefficient missing a set $R$ of positions
equals $\prod_{\ell\in R}b_{\ell i}$ times the coefficient of
$Z^R$ in majority at $g_i{\bf1}+Z$. On inputs of weight below $k$
this is the constant function $g_i$, giving accuracy $k$ by Boolean
inversion. For each batch $i$ let $F_{i,k}$ be this formula,
with $F_{i,0}=0$. Sum over $e_1+\dots+e_{d'}<h$ with $e_i\ge0$.
Multiply the differences $F_{i,e_i+1}+F_{i,e_i}$ on consecutive
intervals of $2e_i+1$ positions, padding on the right by plain
incoming bits both within each interval and at the end. The total
length is at most $d'+2h-2$. Each difference omits at least $e_i$
positions after substitution because its leading terms cancel
for $e_i>0$. Induct on the number of batches. At fixed $e_1$ the
suffix has accuracy $h-e_1$, so its errors omit at least $h$ positions
after multiplication. Replacing the suffix by its leading product
leaves the first differences identically padded. They telescope to
$F_{1,h}$, giving the claimed accuracy. There are at most $2^{d'+h}$ such lists, and expansion of the differences
and leaf polynomials costs $2^{O(s)}$.

A term of $F$ finishes this visit with the incoming server as owner.
For the other summands expand $v_{\ell i}$ in each listed term,
keeping exactly those choices whose selected $u$ positions have
size at most $s-h$. Each position gives at most one pad or one
batch product to the old word. Keep the selected incoming positions
in order and repeat the visit. This is a formal expansion in
distinct position variables before substituting actual bits, so
repetitions of names do not affect the identity.

For sufficiently large $n$, $h\ge s/8$. Hence there are
$O_{p,\eta}(1)$ passes, each with at most $2^{O(t)}$ choices.
At each pass a new slot name uses at most $K_0+1$ times the previous
maximum support, counting initial bits as having support one.
The multipliers and the number of passes are independent of $b_0$.
Every deferred server is distinct from the current owner throughout
the remaining preliminary visits.

For each scheduled pass and possible pair of owners, give one fresh
independent pad per pair of incoming name and batch name. Use a
common dictionary of all ordered tuples of at most $K_0$ old names
and take products locally. Include all earlier local entries when
building the next dictionary. The polynomial size follows by a
constant number of polynomial enlargements. A repeated name pair
uses the same pad within a pass, which is allowed by the identity.
\end{proof}

\subsection{Packing positions after a restriction}\label{sec:sparse}

For each summand let $V$ be the union of the deferred positions.
Enumerate all assignments $\beta$ to these blocks, restricting the
database sum to $z|_V=\beta$. There are at most $2^{p\eta b_0t}$
choices. The names of all deferred bits are now fixed.
The old slots may still depend on the other blocks.

Let $w=\ceil{\log n}$ and $k=\floor{w/b_0}$, taking $w\ge2b_0$.
Split the original $t$ positions into consecutive windows of
length at most $w$, filling all but possibly the last. In each
window collect the selected positions of one deferred server in
order and break them into batches of $k$, with a possible shorter
last batch. Replace each nonempty batch by its product. The incoming
dictionary $a$ at that server includes all nonempty subsets of at
most $k$ positions from any one window, and for each subset all
choices of one share index per position. The server computes this
dictionary from its original shares. Its length $u$ and the length
$s$ of an incoming word satisfy
\begin{equation}\label{eq:sparse}
 u\le\ceil{t/w}2^w 2^{b_0 k}=O(n^3),\qquad
 s\le s_0:=\ceil{t/w}+\eta t/k
      =O\left(1+(1/b_0+\eta)n/\log n\right).
\end{equation}
Both implied constants are absolute. A batch may skip many original
positions. Counting its shape within the window is essential to
maintaining a polynomial dictionary.

Insert the nonempty deferred lists in server order. An insertion
returns a word at its old or incoming owner, just as before.
Unprocessed lists stay at distinct servers other than this owner.
Only the paired reductions of Section~\ref{sec:late} are used.
No small-gap formula or exponent grid is needed in this section.

\subsection{A simultaneous coefficient test}\label{sec:batch}

Use Sections~\ref{sec:masks} and~\ref{sec:late} with the following
parameters. Add a distinguished constant one to the old dictionary
$y$, which includes all old local bits needed for the current input.
Initially $D=t$ bounds its word length. With $k_1$ the least nonnegative integer
such that $4^{k_1}\ge n3^{k_1}$, set
\[
 L=2^{k_1+10}(D+20t+1),\quad T_0=mL,\quad R_0=T_0+m.
\]
Take $M$ to be the least power of two strictly above $T_0+LR_0$.
As before $Q$ is the least power of two above $uL$ and
$E_*=(1+Q)L$. We use the original, unpacked space~\eqref{eq:space}.
A continuing pass produces two old slots per occurrence, using ones
for padding. Thus $d_{i+1}\le2(d_i+q_i)$ with $q_i=\floor{s_i/2}$.
By~\eqref{eq:shrink} there are at most $k_1$ continuing passes.
The sum of $d_i+q_i+1$ over the passes, including a possible
terminal pass, is at most $L$, by summing
$d_i\le2^i(D+2t)$. The total number of raw masks is therefore at most
$L$. We will use at most $10L$ output slots and take $D=10L$ as
the bound for the next insertion.

The quantities $d_i,L,u,Q,E_*$ are bounded by $n^{O_p(1)}$ with
degrees independent of $\eta,b_0$. The old dictionary size $m$ and
the quantities $M,T_0,R_0$ are bounded by $n^{O_{p,\eta,b_0}(1)}$.
This distinction matters because each pair will contribute several
indices of the first kind, while an entire pass will contribute
only a constant number of the second kind.

\begin{lemma}[Simultaneous removal of masks]\label{lem:batch}
For a pass producing $\ell\le L$ raw mask bits, the replacement of
all these bits in~\eqref{eq:term} needs only one additive test.
Each bit independently chooses a summand from a polynomial list,
emits two old slots, and contributes one $S$ factor and an integer
$\Delta$. For a proposed index $0\le c'\le T_0$ the test is
$\sum\Delta=c-c'$. Here the total number of $S$ factors, including
the previous product $H$, is at most $L$.
\end{lemma}

\begin{proof}
For $\lambda=(e,i)$ multiply~\eqref{eq:tel} by $Z^{-Mi}$. As in
Lemma~\ref{lem:absorb} write $eM-1-r=v+Mw'$ and expand the two
powers of $U$. The summands have the form
\[
  Z^\Delta g_{v,j}g_{w',l} S_{\rho,r,k},
  \qquad \Delta=k+j+Ml-Mi.
\]
Retain only summands with $\Delta\ge-R_0$ and denote their sum by
$F_{\rho,\lambda}(Z)$. Each omitted summand has highest degree
strictly below $-T_0$. The full sum is
$\sum_a ([Z^a]P_e(B_\rho))Z^{M(a-i)}$. Consequently the retained
Laurent polynomial has constant term $B_{\rho,\lambda}$ and support
contained in
\[
 [-R_0,-T_0-1]\ \cup\ \{0\}\ \cup\ [M,\infty).
\]
This support assertion is made after summing the retained terms
for this bit.

Multiply the $\ell$ retained polynomials and $H$. A positive tail
from any one of them contributes only in degrees at least
$M-LR_0>T_0$. Without positive tails, any negative tail keeps the
degree strictly below zero since $\deg H\le T_0$. Thus for every
$0\le c\le T_0$,
\[
 [Z^c]\left(H\prod_{\nu=1}^{\ell} F_{\rho_\nu,\lambda_\nu}\right)
    =([Z^c]H)\prod_{\nu=1}^{\ell} B_{\rho_\nu,\lambda_\nu}.
\]
Now distribute the individual choices. The new product of the $S$
factors and $H$ has degree at most $T_0$. Reading its coefficient
at $c'=c-\sum\Delta$ proves the lemma, also for $\ell=0$.
The argument uses no independence among the bits. In particular it
allows the same bit several times.
\end{proof}

The test applies separately at each pass. A new slot emitted in one
pass may enter a different raw mask in the next. We do not move a
coefficient test past this change of names.

\subsection{Public choices in a paired reduction}\label{sec:pattern}

A \emph{pattern} specifies the number and order of output slots,
the grouping of incoming factors, the next owner and the targets
of additive tests. The actual old names and the choices associated
to one occurrence of a name are not part of the pattern. We first
bound the cost of specifying the majority monomial.

\begin{lemma}\label{lem:exceptions}
The terms in the expansion of $\Phi$ in Section~\ref{sec:late},
counted with their expansion multiplicities, can be listed with
$O(q\log(d+q+2))$ bits per description, in time
$2^{O(q\log(d+q+2))}\operatorname{poly}(d+1)$.
\end{lemma}
\begin{proof}
For $r>0$ surviving groups, restrict the majority basis to
nondecreasing binary strings. Every basis element containing a pair
vanishes. The constant and the $r$ singleton functions on these
strings are linearly independent, as is seen by taking successive
differences. Strict majority on them is the bit of rank
$\ceil{r/2}$ in increasing index order. Hence there is exactly one
nonzero choice containing no pair, with no constant term.

At every slot where a different choice is made, at least two
groups are discarded. Specify these exceptional slots in increasing
order and give the selected subsets by listing their indices,
together with the choices in expanding the pair factors.
Across the whole word at most $q$ indices are paired and at most
$q/2$ additional singleton indices occur at exceptions. All other
choices are forced by the survivor set. Use the basis tables from
Section~\ref{sec:late} to check the coefficients. Discard branches
with no survivors. Ordered lists with lengths and a unique encoding
for each choice give the claimed enumeration.
\end{proof}

For a correction specify $J$ from~\eqref{eq:major}. For a successful
exit use $I$ on every group. Fix a term of $\Phi$ as in the lemma.
For each group the selected occurrences are now in a fixed order.
The incoming factors of this pass are specified by the pattern and
the restriction $\beta$. In particular $E,b$ in~\eqref{eq:walk}
are fixed for every fused pair.

\pa{A successful group}
Fix the remaining exponent $e$ and coefficient degree $j$ of its
last $W^e$. Each occurrence independently chooses a continuing
$1\le r\le E$ and a term in $Y_{\lambda,r}+WY_{\lambda,r-1}$, including
degrees of the chosen coefficients. Skip $Y_{\lambda,0}=0$.
Check that the sum of the $r$'s is $E-e$ and that the sum of
degrees of all chosen $Y$ and explicit $W$ coefficients is $b-j$.
This emits one $Y$ bit and either a $W$ bit or a one per occurrence.
The final coefficient of $W^e$ is an additional local bit at Bob.
If the group has no selected occurrence these tests simply give the
original $A$.

\pa{A group in $J$}
Specify the stopping occurrence, the exponent $e$ at that stop,
and the exponent $a$ and degree $b'$ of the new factor $[T^{b'}]W^a$.
If there is no possible stop the branch is absent. In the prefix,
choose $1\le r\le E$ and the $X$ version of~\eqref{eq:k} locally. Check that the
prefix spends $E-e$, that the number of prefix choices with an
explicit $W$ is $a$, and that the chosen $X$ degrees in the prefix
\emph{and at the stop} sum to $b-b'$. Use $X_{\lambda,e}$ at
the stop, even when $e=0$. Retain the later selected slots unchanged.
Drop a factor with $a=b'=0$ as in Section~\ref{sec:late}.
In either type of group, positivity of each expenditure and its
prescribed total guarantee legality at every earlier occurrence.

\pa{Other groups and ordering}
Outside $J$ keep the original two incoming factors and the selected
old slots. Keep the unpaired last factor in a correction or give it
to Bob at a successful exit. The order for new incoming factors is
the one following~\eqref{eq:fuse}. For the old slots use order of
occurrence along the old word, with ties by group index.
A raw $X$ coefficient gives the two slots of Lemma~\ref{lem:batch}.
A retained old slot or $X_{\lambda,0}$ gives that slot and a one,
with $\Delta=0$. An exponent-zero slot in the lemma is filled by
a one at index zero. Use the distinguished input name for every
such one. In particular at any later pass it is an ordinary old bit
and may itself enter a mask. All these conventions are independent
of the value of a named bit.

\subsection{From local choices to products of functions}\label{sec:forest}

\pa{Deferred coefficients}
Start every insertion with $H=1,c=0$. Specify $c'$ after each
continuing pass and impose the one sum from Lemma~\ref{lem:batch}.
Use the terminal priority of Section~\ref{sec:end} at all times.
In particular an empty old word forces a direct exit at Bob.
The pattern determines the final owner of this insertion and
specifies the client weight index, with no extra choices for an
unused field. For an Alice exit the index is determined by the
remaining incoming factor or by the constant one. For a Bob exit
use~\eqref{eq:finish}.

To generate the final word, reserve two positions for each occurrence
of each continuing pass. Put these positions after the ordinary
output in pass and occurrence order. At an occurrence producing a raw
bit, choose a monomial of the associated $S$ if ending at Alice or
of $\widehat S$ if ending at Bob. In the former case its coefficient
is one bit of $R(B)$ or one bit of $U$ times a bit of $P(B)$.
In the latter it is one bit of $R(C)$ or a bit of $P(C)$ times $X$,
with the $X$ degree recorded separately. Fill spare positions with
ones of this insertion's terminal owner. At a nonraw occurrence
emit two ones and zero degrees. Check the sum of the $(Z,X)$ degrees
against $(c,0)$ at Alice or $(c-v,j)$ at Bob for the final $c$
and the chosen index $(j,v)$ in~\eqref{eq:finish}. A negative target or one
above the public degree bound gives zero. Only the terminal sum is tested for these
monomial choices. In particular a prefix of these degrees need
not match the index at an earlier pass.

The ordinary output is the old word for an Alice exit, all remaining
incoming factors for a direct Bob exit, or the two bits per occurrence
of a successful pass followed by the remaining power coefficients
in group order and the possible unpaired bit. There are at most
$2L$ reserved positions, and at most $2L+t+1$ ordinary positions.
The resulting word fits $10L$. Subsequent insertions treat its
positions alike. All coefficient bits of the powers used for direct
outputs can be included in the owner's local dictionary. The output
length, ordering and owner are entirely fixed by the pattern.

\begin{lemma}\label{lem:forest}
For fixed preliminary summand and restriction, the choices in all
the remaining insertions can be summed using a list of at most
\begin{equation}\label{eq:forestcost}
       2^{O_p(s_0\log n)+O_{p,\eta,b_0}(\log^2 n)}
\end{equation}
patterns and interpolation points. For each item its answer, apart
from the client weight, is a scalar times a product of at most $t$
functions with values in a common binary extension field of degree
$O_{p,\eta,b_0}(\log n)$. Each function depends on the record only
through one of the old names of Lemma~\ref{lem:prelim}. The final
owner can compute the functions from its query in polynomial time
per item, given their arguments.
\end{lemma}

\begin{proof}
Every compatibility check just described is an equality of a sum
of local integers with a public target. For each such check introduce
a formal variable. Mark each local option with the monomial whose
exponents are its contributions to the corresponding checks.
For a $\Delta$ check shift every contribution by $R_0$, including
the zero contributions, and increase the target by $R_0$ times
the fixed occurrence count. All degrees are then nonnegative.
The coefficient of the target monomial keeps precisely the legal
choices, by distributivity. Use separate variables at separate
passes. A legal choice of all the indices has a unique pattern
once the expanded summands and their orders are specified. In
particular the remaining exponent, the coefficient degree of each
residual power and the next coefficient index are determined by
the selected summands. There is no choice of a stop for a group
outside $J$.

For a variable marked by contributions $\delta_\nu$, use a
degree bound $\sum_\nu\max_{\lambda,\theta}\delta_\nu(\lambda,\theta)$.
The maxima range
over all possible parent names and options, including choices that
fail a different check. The grids must be fixed before seeing any
record or query.
Use a set of distinct points of size one more than that bound.
Extract the joint coefficient by tensoring the univariate Lagrange
formulas. A zero degree needs just one point. Choose a common field
large enough for all these grids, constructing its defining
polynomial by exhaustive search in polynomial time. All Boolean
identities have been applied to the original bits. The field is used
only to sum and multiply weights on choices of names.

Fix one grid point. The checks have now been replaced by local
weights. Follow the positions, starting with each old position
of Lemma~\ref{lem:prelim}. A position can be selected by several
groups. At each of these occurrences a single choice produces a
tuple of children, including any reserved positions. For example,
at a positive $X$ index the choice includes the raw bit index,
the two powers, and the monomial of the corresponding terminal
polynomial. These choices can be correlated within a tuple.
Each child's name is nevertheless a function of the single parent
name and that choice. A child has exactly one parent. Reserved
positions skip directly to the next insertion or the final output.
All incoming names, including those introduced by a correction,
are now fixed by the restriction and pattern. Output positions
created solely from those names start additional trees with no
dependence on the remaining record. No operation joins two old
names to determine a child name.

More explicitly, at a final leaf use the bit named by its input
at the final server. At an internal position $x$ with input name
$\lambda$ compute a table by the rule
\[
 f_x(\lambda)=
 \prod_{\nu\text{ at }x}\ \sum_{\theta\in\Theta_\nu(\lambda)}
       w_{\nu,\theta}
       \prod_{y\text{ child of }\nu}
            f_y\big(\lambda_y(\lambda,\theta)\big).
\]
Here $w_{\nu,\theta}$ is the evaluated marking monomial. A copied
slot uses one deterministic option and a discarded slot contributes
one. Empty option sets give zero. Repeated occurrences use distinct
positions even if their names coincide. Structural zeros remove
only a local option, never a position of a surviving option. Tables
are filled backwards for every possible name, including names
of bits at other servers. The entries require only indices until
the final leaves. This prevents a hidden dependence on another
server's query. The number of positions, names per table and local
options per name are all polynomial in $n$ for fixed parameters.
Absorb record-independent trees and interpolation weights into the
scalar. This proves the product assertion.

It remains to count the items. For a pass with $q$ groups,
Lemma~\ref{lem:exceptions}, the subset $J$, the stop positions and
all power indices and counts use $O_p(q\log n)$ bits. Their degree
bounds for interpolation are $n^{O_p(1)}$, since they involve only
$d_i$, the incoming powers, $u$ and the number of occurrences.
For instance the prefix expenditure, chosen coefficient degrees
and explicit-power count are bounded by $d_iE,d_i uE,d_i$
respectively even before the tests. Their grids add $O_p(q\log n)$
bits. The old names can have a much
larger polynomial range. Choices involving them stay inside the
tables, except for the batch sum in each pass and the terminal
degree checks and client indices in each insertion. With $a$ occurrences the shifted batch degree is at most
$a(R_0+mM^2)$ by the formula for $\Delta$, and the terminal degrees
are at most $mL,L$. These checks need
$O_{p,\eta,b_0}(\log n)$ bits per pass including their grids.
There are $O_p(\log n)$ passes in total and
$\sum_i q_i=O_p(s_0)$ by~\eqref{eq:shrink}. Enumeration in the
same bound follows by listing each successive pattern with its
publicly computed lengths, rejecting impossible specifications
at that step. The cost bound also covers such prefixes and building
the majority tables. This proves~\eqref{eq:forestcost}.
\end{proof}

\subsection{Binary tables and online work}\label{sec:store}

\pa{Returning to bits}
Fix a binary linear projection on the common field taking one to
one. Apply it separately to each weighted product, absorbing the
scalar into the projection. This preserves the sum in each coordinate
since the target coefficients and the client weights are binary.
Pad the roots by ones to a power of two $R$ between $t$ and $2t$.
We claim that each projected product can be listed as a sum of
$2^{O(t)}$ products of Boolean root functions with an absolute
constant in the exponent for sufficiently large $n$.

Here is the field reduction of~\cite[Section~6]{D}, including a
first change of field to ensure uniformity. Represent each field
element by a binary polynomial of degree below the field degree
$v=O_{p,\eta,b_0}(\log n)$. The projection of the product is a
binary linear function of the coefficients of their ordinary
polynomial product, since reduction modulo the defining polynomial
is linear. For large enough $n$, $v\le R$. Interpolate the ordinary
product using $1+R(v-1)$ points in a binary extension of degree
$O(\log R)$ with an absolute constant. Each evaluation is a product
of separate root evaluations. The weighted sum of these products
equals the desired bit in the new field. Project again to bits,
absorbing each interpolation weight into the corresponding binary
functional.

For clarity, at a node of $2^j$ inputs in a field of degree at most
$C(j+1)$, split the product into halves $x,y$. For a binary basis
$e_a$ with coordinate maps $\chi_a$ use
\[
           \psi(xy)=\sum_a \chi_a(x)\psi(e_a y).
\]
Interpolate each half as above into a field of degree $Cj$, enough
for $1+2^{j-1}C(j+1)$ points for an absolute sufficiently large
$C$. At a leaf apply the functional directly. A node at height $j$
needs $O(j+1)$ bits of choices. Their sum is $O(R)$, including
the first change of field. This also bounds the logarithm of the
listing time up to polynomial work per item. Every new Boolean
function has the support of a single original root or a subset of it.

\begin{proof}[Proof of the polynomial-storage bound for the interval construction]
Prepare the preliminary dictionaries in Lemma~\ref{lem:prelim}
and then one family of arrays~\eqref{eq:space} per possible ordered
pair of distinct servers at each of at most $p-1$ further insertions.
Include both orders since a deferred server can precede the current
owner in the original order. Use the same family for all public
patterns at that stage. Include all local output names from the
previous stages, and use only the dictionary~\eqref{eq:sparse}
for the incoming powers. A repeated server in a different stage uses
a fresh family. The initial shares and these arrays are generated
before the single round. Their lengths, generation time and the
number of possible sequences of owners and weight indices are
polynomial in $n$ for fixed $p,\eta,b_0$.
Preliminary visits use no client weights. Use one coordinate per possible sequence,
including its length and the owner at the end of the preliminary
visits. Tag each weight by the insertion number, ordered pair of
endpoints and exit owner. This determines the intended dictionary
even when empty deferred lists are skipped. Use the product of these
weights to decode, with product one for an empty sequence. The conditional simulation in Section~\ref{sec:setup} applies both
to the preliminary independent bit pads and to every later array.
The incoming dictionary and every old entry are functions of the
respective local history. Thus any $p-1$ queries have a joint law
independent of the target.

A label $\lambda$ comprises a preliminary term, a restriction,
a pattern with its grid point and a term of the binary field
reduction. All choices are public. Number the labels in their
enumeration order and retain every basis and grid index even when
the resulting functional vanishes. In particular a query-dependent
scalar changes only the truth tables. The label fixes the responding
server, the coordinate and the root supports $S_i$, from which
we remove the blocks of $V$. For each tuple of Boolean truth
tables $T_i$ on these supports store the bit
\begin{equation}\label{eq:fasttable}
  \mathcal P[\lambda,T_1,\ldots,T_R]
     =\sum_{z:\,z|_V=\beta} x_z\prod_{i=1}^R T_i(z|_{S_i}),
\end{equation}
where $x$ is the database with missing records set to zero.
There is no disjointness assumption on the $S_i$. The address
inside a label has at most $R2^{b_0K}=O_{p,\eta,b_0}(n)$ bits.
Use fixed padding or offsets for the tables in a common layout
replicated at every server. Each entry is linear in $x$ and can
be constructed by scanning the padded database.

The responding server makes one probe per assigned label. It
calculates the table arguments by Lemma~\ref{lem:forest} and the
field reduction, evaluating each root on all assignments to its
support. This takes polynomial time in $n$ per label. Every address
uses only public data and the local query. The server XORs the
probed bits into the prescribed coordinates. The XOR circuit is
fixed independently of the query. For each preliminary term and
each record exactly one restriction is applicable. Summing the
labels restores all the coefficient extractions and the paired
identities. Decoding then gives~\eqref{eq:block} on that record,
so the reply sum is exactly $x_\alpha$.

By Lemmas~\ref{lem:prelim} and~\ref{lem:forest} and the binary
reduction, the logarithm of total online work, including listing
the labels, generating addresses and adding probed bits, is at most
\begin{equation}\label{eq:fastcost}
 p\eta b_0t+O_{p,\eta}(t)+O_p(s_0\log n)
                    +O_{p,\eta,b_0}(\log^2 n).
\end{equation}
Using~\eqref{eq:sparse} and dividing by $n$, the limit superior is
at most
\[
       p\eta+C_p(\eta+1/b_0)+C_{p,\eta}/b_0 .
\]
Choose $\eta$ small enough that $(p+C_p)\eta<\epsilon/3$, then
$b_0$ large enough that $(C_p+C_{p,\eta})/b_0<\epsilon/3$.
This gives $O_{p,\epsilon}(N^\epsilon)$ online work. In particular
the label index needs only $O_{p,\epsilon}(n)$ bits, so the complete
storage and deterministic preprocessing time are polynomial in
$N$. All enumerations use finite integer ranges. The constants
can be fixed once for each $p,\epsilon$ using rational slack in the
two inequalities. This finishes the proof.
\end{proof}

\section{Quasilinear time without preprocessing}\label{sec:bulk}

We now remove preprocessing and obtain a smaller overhead than
in Theorem~\ref{thm:pir}. The protocol and queries are those of
Section~\ref{sec:fast} with suitable constants. The servers evaluate
many records together. The improvement applies to a large subcube
of addresses, even when its free bits are scattered.

\begin{theorem}\label{thm:bulk}
Fix $p\ge2$ and $0<\delta\le1$. There is a choice of parameters in
Section~\ref{sec:fast} with the following additional property. For
any subcube of $\{0,1\}^n$ with $f\ge\delta n$ free bits, each server
can generate its entire vector of unit answers at every point of
that subcube in $2^f n^{O_{p,\delta}(1)}$ bit operations from its
query alone. Here the unit answers are the coefficients of the
database bits in the reply, before client decoding. For the same
queries, a single unit answer can be computed in
$2^{\delta n/8} n^{O_{p,\delta}(1)}$ time.
\end{theorem}

The idea is to view each product in~\eqref{eq:fasttable} as a
function of a row and a column. For a small enough list of products,
one rectangular matrix multiplication computes the sum on every
row-column pair. The obstacle is a function using bits from both
sides. A bounded support by itself would give poor parameters,
since $K$ grows rapidly as $\eta$ decreases. We use the order in
which the preliminary reductions consume their inputs. It yields
a short list of possible row and column intervals, whose size is
independent of $K$ and $b_0$.

\subsection{Separating two intervals}

Use the left-to-right version of the one-mask formula in
Lemma~\ref{lem:prelim}. In a listed term the batch indices of the
chosen masks, read in incoming order and ignoring plain incoming
bits, are nondecreasing. Indeed each batch occupies its own
interval, including any right padding. In a correction, substitution
keeps the same order when a mask is replaced by its batch product
or its pad. Output the new slots in incoming order.

For bookkeeping give each source of blocks in the old word a
separate index. Start with one source for the initial word of
server 1. At each preliminary pass introduce a new source for its
incoming subsequence, even if that server has appeared before.
Tag occurrences separately even when their names agree.
This includes taking the incoming word directly when the old word
is empty. Deferring a list adds no source. A bound on the number of
sources in any preliminary term is
\[
 r=1+(p-1)\big(2+\ceil{\log(1/\eta)/\log(8/7)}\big).
\]
The bound follows from the shrinkage in Lemma~\ref{lem:prelim}.
An old slot can inherit several blocks from a given source.

\begin{lemma}\label{lem:cuts}
Set $h=8r^2+4$. Partition the first $h\floor{f/h}$ free bits, in
address order, into $h$ consecutive intervals of length
$\floor{f/h}$. For each preliminary summand one can specify
$O_{p,\eta,b_0}(1)$ exceptional bits and choose two different
intervals so that, on fixing the exceptional bits, no old slot
of Lemma~\ref{lem:prelim} depends on bits from both intervals.
The partition is common to all summands. The choices can be found
in polynomial time in $n$ per summand.
\end{lemma}
\begin{proof}
Ignore bits outside the partition, which will be fixed separately.
First mark all bits of blocks meeting two intervals. At most $h-1$
blocks need this treatment. For each source separately, maintain
the following assertion along the current word. At each slot the
unmarked blocks from this source that meet the partition lie in
one interval, if any. The sequence of these interval numbers, after
omitting empty entries, is nondecreasing.

The assertion holds when a source is introduced, since each incoming
list is an ordered subsequence of original positions. At the next
grouping, for a fixed old source, at most $h-1$ batches contain
more than one interval number. Each such batch contains an internal
strict increase in the sequence, and the batches are disjoint.
Mark the bits of all blocks of that source in these batches.
Marking a block everywhere can only delete entries. Each batch
has at most $K_0K$ blocks by the preliminary support bound.
The unmarked interval numbers are now nondecreasing across batches.
The outgoing sequence for this source is obtained by omitting or
repeating batches in order, so the assertion persists. This proves
the assertion by induction and bounds the number of marked bits by
$b_0(h-1)(1+r^2 K_0K)$. A direct replacement of an empty word also
respects the assertion.

For any two distinct sources, read only final slots where both give
an interval number. The sequence of pairs is nondecreasing in both
coordinates. There are at most $2h-1$ distinct pairs, since the
coordinate sum strictly increases at each change. A single source
cannot supply two intervals at a slot. Consequently at most
$\binom r2(2h-1)<\binom h2$ unordered pairs of different intervals
occur together. Choose the first absent pair in lexicographic order.
All the steps inspect only the support lists.
\end{proof}

\subsection{Computing sums on a subcube}

\begin{proof}[Proof of Theorem~\ref{thm:bulk}]
Expand~\eqref{eq:fasttable} for a single address $z$. For each
answer coordinate the function to compute is a sum of terms of the
form
\[
          [z|_V=\beta]\prod_i T_i(z|_{S_i}).
\]
The indicator is itself a product of single-bit tests. The other
factors have supports contained in the final old slots of the
preliminary reductions. Thus Lemma~\ref{lem:cuts} applies. Split
each term into a sum over assignments to its marked bits, using a
product of single-bit indicators for agreement and substituting the
assigned constants inside the factors. This increases the number
of terms by only a constant factor. It also works when a marked
bit is fixed by the subcube or by the restriction.

Let $l=\floor{f/h}$ and $a=2^l$. Choose $\eta$ and $b_0$ so the
total number of expanded terms is at most $a^{1/10}$ for all
sufficiently large $n$. To see that this is possible, recall that
$h=O_p(1+\log^2(1/\eta))$. Hence $\eta h$ tends to zero. In
the bound following~\eqref{eq:fastcost} choose first $\eta$ with
$(p+C_p)\eta<\delta/(40h)$, then $b_0$ with
$(C_p+C_{p,\eta})/b_0<\delta/(40h)$. The exceptional-bit factor
adds only $O_{p,\eta,b_0}(1)$ to the logarithm. There is slack for
rounding and all lower order terms. The same bound on the label
list gives the single-point assertion by direct evaluation. Any
smaller prescribed positive exponent for the preprocessed work
or for a single point can be met by decreasing $\eta$ first and
increasing $b_0$ afterwards.

Group terms by their chosen pair of intervals and answer coordinate.
For one group, fix all free bits outside its two intervals.
Every term is now $U_\lambda(x)V_\lambda(y)$, where $x$ and $y$
are the two $l$-bit assignments. Put constant factors on the first
side. The matrices $(U_\lambda(x))_{x,\lambda}$ and
$(V_\lambda(y))_{\lambda,y}$ can be filled in
$a^{1+1/10}n^{O_{p,\delta}(1)}$ time by the local evaluation
of Section~\ref{sec:forest} and the binary field reduction.
Multiply them over $\F$. We use Coppersmith's rectangular
multiplication algorithm~\cite{C} in the uniform form of
Williams~\cite[Lemma~4.3, Corollary~4.4 and Appendix~C]{W}.
It computes this product in $a^2\operatorname{polylog}(a)$
bit operations. Equivalently, use the integer product of the
two binary matrices and take parities. For integer dimensions one
can pad the outer sizes to $2^{10\ceil{l/10}}$ and the inner one
to $2^{\ceil{l/10}}$, changing the cost by only a constant factor.

There are $2^{f-2l}$ settings of the other bits. The number of
interval pairs is constant and the number of coordinates is
polynomial in $n$. Accumulate each matrix entry at the corresponding
address. Even writing and sorting by address costs only an additional
polynomial factor in $n$. The product $2^{f-2l}a^2=2^f$ gives the
time bound. The finite fallback can generate the unit vectors of
the whole-database answer directly.
\end{proof}

\begin{corollary}\label{cor:scan}
For every fixed $p\ge2$ and $0<\tau\le1$ there is one-round
perfect PIR private against $p-1$ servers with polylogarithmic
communication, client time and randomness, and with
$N\operatorname{polylog} N$ bit operations per server without
preprocessing. Each server can read the original database once
in order and use $O_{p,\tau}(N^\tau)$ additional bits of storage.
The same queries admit the preprocessed option of
Theorem~\ref{thm:fast} for any simultaneously prescribed fixed
$\epsilon>0$, allowing dependence on $\epsilon$ in the bounds.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:bulk} with a fixed rational $0<\delta<\tau/2$ to consecutive
suffix subcubes with $f=\ceil{\delta n}$ free bits. Generate
their unit answers in order, sorting within a subcube if needed,
and accumulate the product with each successive database bit.
Padding bits are treated as zero. Time per subcube also bounds
its temporary storage, and $2^f n^{O_{p,\tau}(1)}=O_{p,\tau}(N^\tau)$.
Reuse this space for the next subcube. The sum of the running
times is $2^n n^{O_{p,\tau}(1)}$. The calculation implements the
same linear answer as~\eqref{eq:fasttable}. For smaller prescribed
$\epsilon$ use the simultaneous parameter choice in the proof above.
\end{proof}

\section{A linear number of word operations}\label{sec:linear}

We sharpen the scan bound on a word RAM. Two features of the
preceding proof are important. The two intervals can be shortened
to different lengths, and there are many independent matrix products
of exactly the same shape. We will evaluate one Boolean circuit on a
word of instances at once. To make this work we must count additions
as well as bilinear rank. To avoid a factor for the response length,
we also compute the contribution of every label at once.

\begin{theorem}\label{thm:linear}
For each fixed $p\ge2$, $0<\tau\le1$ and $\epsilon>0$, one choice
of queries in Corollary~\ref{cor:scan} allows an unpreprocessed
server to compute its reply with a single sequential read of
the database, $O(N)$ operations on $\Theta(\log N)$-bit words and
$O(N^\tau)$ auxiliary bits. It still admits the $O(N^\epsilon)$
online option with polynomial preprocessing. The constants may
depend on $p,\tau,\epsilon$.
\end{theorem}

Word operations here include random access to temporary memory,
integer addition, comparisons, shifts and bitwise Boolean operations.
The bound is per \emph{database bit}. We do not assert a constant
number of operations per packed database word.

\subsection{A rectangular multiplication circuit}\label{sec:thin}

We use the sparse tensor in Coppersmith's method~\cite{C} with the
two weight restrictions of Lee~\cite[Section~5]{Lee}. We give a
specialization over $\F$ for which both input embeddings are
permutations with zero padding. It uses fewer columns than the
full rank bound in~\cite{Lee}. This permits a direct count of all
the gates in the resulting circuit.

\begin{lemma}\label{lem:thin}
For large integers $d$, put
\[
 m=\ceil{5d/6},\quad w'=\floor{(d-m)/2},\quad
 I=2^m,\quad J=2^{m+\floor{\log\binom d m}-4},\quad K'=2^{w'}.
\]
For the trilinear form
$\sum_{i,j,k} X_{ij}Y_{jk}Z_{ki}$ of dimensions $I,J,K'$,
the product on any two inputs giving the coefficients of the
third can be computed by a binary circuit with $O(IJ)$ AND gates
and $O(dIJ)$ XOR gates, with fan-in at most two. A description
can be generated deterministically in $2^{6d}\operatorname{poly}(d)$
bit operations.
\end{lemma}

\begin{proof}
Start with three sparse arrays having the entries
\[
 A=\begin{pmatrix}a_{00}&a_{01}&a_{02}\\0&a_{11}&a_{12}\end{pmatrix},
 \qquad B=\begin{pmatrix}b_{00}&b_{01}\\b_{10}&0\\b_{20}&0\end{pmatrix},
 \qquad C=\begin{pmatrix}c_{00}&c_{01}\\c_{10}&0\end{pmatrix}.
\]
For ease of checking, the five products used here are the rows
of the following table. This is the formula in~\cite[(2)]{Lee}
at $x=1$ over $\F$.
\[
\begin{array}{c|ccc}
s&A&B&C\\\hline
1&a_{00}+a_{01}&b_{10}+b_{00}&c_{00}\\
2&a_{00}+a_{02}&b_{20}&c_{00}+c_{10}\\
3&a_{00}+a_{11}&b_{10}+b_{01}&c_{01}\\
4&a_{00}+a_{12}&b_{20}+b_{01}&c_{01}+c_{10}\\
0&a_{00}&b_{10}+b_{20}&c_{00}+c_{01}
\end{array}
\]
Take the $d$-fold tensor power of the sum of row products.
Set entries to zero unless the column index of $A$ and the row
index of $B$ each have exactly $m$ nonzero coordinates, and the
column index of $B$ and row index of $C$ each have weight $w'$.

After these restrictions the tensor equals the similarly restricted
power of $\operatorname{tr}(ABC)$. Indeed, besides the six terms of
the trace, the one-coordinate expansion after cancellation contains
\[
 a_{01}b_{00}c_{00}+a_{11}b_{01}c_{01}
 +a_{12}b_{01}(c_{01}+c_{10})
 +(a_{02}+a_{12})b_{20}c_{10}.
\]
The first four extra monomials strictly increase the nonzero
indicator of the $A$ column relative to the $B$ row. No monomial
decreases it. Equality of total weights excludes all four. The
last two strictly increase the $C$ row relative to the $B$ column,
and are now excluded in the same way.

\pa{Encoding dense inputs}
For each $m$-subset $S$ of $[d]$, let $V_S$ be the coordinate
space on $S$. Pair the positions of its complement in increasing
order, ignoring a possible last position. The binary vectors $k$
choosing one position of each pair, zero elsewhere, form an affine
space $D_S$ of dimension $w'$ and weight $w'$. We can choose two
binary linear maps
\[
        H:\F^d\longrightarrow\F^m,\qquad
        G:\F^d\longrightarrow\F^{w'}
\]
that restrict to bijections on $V_S$ and $D_S$, respectively,
for at least $\binom d m/16$ common sets $S$.

To see this, for a family of $a$-dimensional subspaces choose
the $a$ rows of a map successively. After $j$ rows, keep spaces
on which these rows are independent. A uniform next row retains
on average a fraction $1-2^{j-a}$, so take the best of all $2^d$
rows. The total fraction retained is at least
$\prod_{v=1}^a(1-2^{-v})\ge1/4$, by separating the first factor
and bounding the remaining product below by $1-\sum_{v\ge2}2^{-v}$.
Apply this first to $V_S$ and then to the direction spaces of
$D_S$ for the surviving sets, counting the spaces with multiplicity indexed
by $S$. The second map is bijective on the
affine translate as well.

There are $2^m$ ternary indices $j$ supported exactly on each
such $S$. Use any $J$ of the resulting indices for the dense
middle dimension, in a fixed order. For such $j$ with support $S$
put
\[
 A_{ij}=X_{H(i),j}\quad(i\in V_S),\qquad
 B_{jk}=Y_{j,G(k)}\quad(k\in D_S),\qquad
 C_{ki}=Z_{G(k),H(i)}
\]
at allowed entries of the tensor powers, setting all unused entries
to zero. In the last formula use all structurally allowed entries
with $k$ of weight $w'$, independently of $j$. A triple used at
$j$ has disjoint supports for $i,k$, hence its $C$ entry is allowed.
Both outer dense indices occur bijectively and independently at
each retained $j$. This gives exactly the claimed trilinear form.
Each dense $X$ or $Y$ entry is copied to one sparse position.
The $Z$ entries can be copied many times.

\pa{Counting gates}
Only row strings $s\in\{0,1,2,3,4\}^d$ with at least $m$ nonzeros
are needed. Row symbol zero forces column index zero in $A$. Their number is
\[
       W=\sum_{v=m}^d\binom d v 4^v
           \le5\binom d m4^m=O(IJ),
\]
since consecutive summands have ratio at most $4(d-m)/(m+1)\le4/5$.
It remains to compute the three maps to these rows.

Apply each table column as a linear transform in one coordinate
at a time. An intermediate entry is indexed by a processed prefix
of row symbols and an unprocessed suffix of input symbols.
For $A$ give $a_{00}$ the symbol zero and assign symbols $1,2,3,4$
to $a_{01},a_{02},a_{11},a_{12}$, respectively. The number of nonzeros
can only increase in each forward step. The input starts with
$m$ nonzeros, so every layer needs at most $W$ entries.
For $B,C$ discard a prefix if even filling the suffix with
nonzeros could not reach $m$. The input alphabets have at most
four symbols. Encoding each suffix symbol injectively by a nonzero
row symbol injects the retained layer into the same set of $W$
strings. Thus each layer uses $O(W)$ gates. The copies of $Z$
cost at most $3^d$ wires, also $O(W)$ since $4^m\ge3^d$.

To obtain a matrix product, multiply the two input transforms
entrywise and apply the transpose of the third transform, including
the copies or padding. A linear circuit transposes by reversing
its wires and summing the contributions at each fan-out, with
linear cost in its wire count. This proves both gate bounds.
Trying all candidate rows on all supports costs
$2^{2d}\operatorname{poly}(d)$ bit operations. Even enumerating
all $5^d$ strings per layer and finding incident wires by direct
scans fits $2^{6d}\operatorname{poly}(d)$. The construction is uniform.
\end{proof}

\subsection{Evaluating all reply coordinates together}

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Take a fixed rational $0<\delta<\tau/2$ and again use suffix
subcubes with $f=\ceil{\delta n}$ free bits. In the proof of
Theorem~\ref{thm:bulk} replace the two denominators $40h$ by
$400h$. Choose the constants small enough for the prescribed
preprocessed exponent as well. Then the list of expanded terms
has size at most $2^{l/100}$ for sufficiently large $n$, with
$l=\floor{f/h}$ as before. We group only by the pair of intervals,
\emph{across all answer coordinates} at the responding server.

Use Lemma~\ref{lem:thin} with $d=\floor{l/4}$. Both $\log I$ and
$\log J$ are at most $2d\le l$, and
$w'\ge l/48-O(1)\ge l/100$ eventually. Use the first $\log I$
bits of the first interval and the first $\log J$ bits of the
second interval. For a fixed assignment to all other bits of the
subcube let $X$ be the resulting $I$ by $J$ matrix of database bits.
Each term in this group is $U_\lambda(i)V_\lambda(j)$ on the two
chosen index sets. Put $Y_{j\lambda}=V_\lambda(j)$, using zero
padding to $K'$ columns. By one application of the lemma form $XY$.
Now add
\[
                    \sum_i U_\lambda(i)(XY)_{i\lambda}
\]
to the coordinate of label $\lambda$. This assigns every contribution
to its own coordinate and needs no matrix product per coordinate.

There are $P=2^f/(IJ)$ independent matrices of this shape for
each interval pair. They have identical wiring. The circuit can
be generated once within $2^{6d}\operatorname{poly}(n)=o(2^f)$
time. Constructing the two thin input lists and accumulating the
final dot products over all matrices costs at most
\[
         P(I+J)K' n^{O_{p,\delta,\epsilon}(1)}=o(2^f)
\]
since $\min(I,J)\ge2^m$ and $K'\le2^{d/12}$. This includes listing
the terms, computing their local functions and all per-label
routing. The ordering, padding and assignments of labels can be
kept fixed across instances, including terms that evaluate to zero.

Read the subcube into temporary memory. For a given pair, distributing
its bits among the $P$ matrices and packing corresponding entries of
$\Theta(n)$ instances into a word takes $O(2^f)$ word operations.
Indeed the row and column bits are two contiguous substrings of
the suffix. A constant number of shifts and masks suffices to extract
them and concatenate the remaining bits into an instance index.
Take a power-of-two word length $2^k\ge n+1$ of order $n$.
For instance index $u$ use lane $u\bmod 2^k$ of the word indexed
by concatenating $\floor{u/2^k}$ with the row and column indices.
The generated gate list gives predecessor indices explicitly. The instance count
is much larger than the word length since $IJ\le 2^{3d}$.
The same packing for the thin input and unpacking for the output
are covered by the preceding thin-list bound. Each gate in a
batch is a single bitwise operation with constant addressing cost.
The total for the circuits is
\[
              O\big((P/n+1)dIJ\big)=O(2^f).
\]
Use only one packed batch of gate values at a time. The entire workspace
per subcube fits $2^f n^{O_{p,\delta,\epsilon}(1)}$ bits.
There are a constant number of interval pairs. Repeating over the
successive subcubes proves the result. No table derived from the
database is available before the scan.
\end{proof}

\subsection{Batches of queries and linear storage}\label{sec:linearstore}

The matrix product has room for columns from different requests.
Moreover the three transforms in Lemma~\ref{lem:thin} have different
costs. Our upper bound retains the factor $d$ only for the database
transform.
These observations give a third way to use the same queries.

\begin{theorem}\label{thm:requests}
Fix the parameters of Theorem~\ref{thm:linear}. There is a constant
$\nu>0$ such that a server can answer up to $\floor{N^\nu}$
independent requests together in one sequential scan with $O(N)$
word operations in total. Alternatively, it can construct a common
linear encoding of $O(N)$ bits in $O(N)$ word operations. From
this encoding a batch takes $O(N/\log N)$ word operations in total,
with one sequential read of the encoding. Both algorithms use
$O(N^\tau)$ auxiliary bits beyond the input and stored output.
Per-request communication and client
work are unchanged. Each request uses fresh independent coins.
\end{theorem}

\begin{proof}
Use the parameters of the preceding proof. We can take
$\nu=\delta/(200h)$. For each interval pair concatenate the lists
of labels for all requests, assigning a separate column to each
occurrence. For sufficiently large $n$ their count is at most
\[
 N^\nu 2^{l/100}
    \le 2^{3l/200+O(1)}
    \le K'.
\]
Indeed $l=\floor{\ceil{\delta n}/h}$ and $\log K'\ge l/48-O(1)$,
where $1/48>3/200$. Put the request index in the routing
information for the final dot products. All costs in the proof
of Theorem~\ref{thm:linear} used the full width $K'$. The same
database matrix $X$ occurs for every request. Thus the scan bound
holds for the entire batch. The query strings and reply accumulators occupy
$N^\nu n^{O(1)}=o(N^\tau)$ bits. For a fixed public batch size,
each coalition's joint query law is a product of target-independent
laws, even for repeated targets. All further computation is local
and deterministic.

\pa{The two smaller transforms}
In the proof of Lemma~\ref{lem:thin}, consider the $B$ or $C$ map
at a layer with $k$ unprocessed coordinates. We injected that layer
into the row strings of weight at least $m$ by filling its last
$k$ symbols with nonzeros. A string ending in a run of $a$ nonzeros can be charged at most
once in each of the layers $k=0,\ldots,a$.
More precisely the sum of all the layer sizes is at most
\[
 \sum_{v=m}^d 4^v\sum_{k=0}^v \binom{d-k}{v-k}
 =\sum_{v=m}^d 4^v\binom{d+1}{v}
 =\sum_{v=m}^d 4^v\binom d v\frac{d+1}{d+1-v}.
\]
For $v\le 11d/12$ the last ratio is bounded by $12$.
For larger $v$ it is at most $d+1$, while the tail relative to
the first summand of $W$ is $O((4/5)^{d/12-1})$ by the ratio
estimate in the lemma. Hence the total is $O(W)=O(IJ)$.
The maps, their transposes and the pointwise ANDs together cost
$O(IJ)$ gates when the transformed $A$ input is supplied.

\pa{Encoding and reading}
During setup perform only the $A$ transform on each database matrix,
using the same packing across instances as in the preceding proof.
For each subcube, pair and batch of instances, write the $W$ output
words in row-string order. They are binary linear in the original
database. This layout depends only on sizes. There are
$O(PW)=O(2^f)$ stored bits per pair and subcube. Setup is part of
the previous scan and hence fits $O(N)$ word operations. The
layout is common to all servers and all requests.

Online, generate the circuit for the two smaller transforms once.
For each packed batch compute the $W$ words of the $B$ transform
first. Read the $W$ encoded database words in order and AND each
with its corresponding word. Apply the transposed $C$ transform
to this temporary array. This uses $O(Wn)$ temporary bits for
the gate values in one batch. These operations cost $O((P/n+1)IJ)=O(2^f/n)$ per pair and
subcube. Generation and the thin lists cost $o(2^f/n)$, since
$6d\le3f/(2h)$ and $K'/\min(I,J)$ is exponentially small in $d$.
In particular these bounds cover packing and unpacking the thin
sides. There is no dense rearrangement during the online algorithm.
Summing proves the stated word bound, with the same workspace.
\end{proof}

Here $\nu$ can be very small. The linear encoding pays for a full
sequential read on every batch. The polynomial encoding in
Section~\ref{sec:fast} instead supports sublinear online work for
one request by using random access.

\section{Distributed point functions and private tables}\label{sec:dpf}

Let $V$ be a fixed set of parties and $\A$ a nonempty downward-closed
family of possible corruptions. Write $\M$ for its maximal members.
Assume $S\cup T\ne V$ for all $S,T\in\A$ (the $Q^2$ condition).
This includes $2r+1$ parties with any $r$ corruptions, for fixed $r$.

\begin{corollary}\label{cor:dpf}
For any fixed such family there are perfectly private binary
distributed point functions with XOR reconstruction, key length
and generation time $n^{O_\A(1)}$, and point evaluation in
$2^{O_\A(n/\log n)}$ bit operations. The keys hide both the target
$\alpha$ and the payload $\beta\in\F$.
\end{corollary}
\begin{proof}
Use the holder construction of Zyskind~\cite[Section~6]{Z}.
With $|\M|$ virtual servers give query $q_S$ to all parties in
$H_S=V\setminus S$. Independently for every $S$, share $\beta c_S$
uniformly and additively among $H_S$ as $\omega_{S,i}$.
Party $i$ returns
\[
          \sum_{S:i\in H_S}
                    \langle\omega_{S,i},A_S(q_S,z)\rangle .
\]
Summing over all parties gives $\beta[z=\alpha]$. Each maximal
coalition $T$ misses query $q_T$ and sees a proper subset of
every sharing since $H_S\setminus T\ne\varnothing$. Even conditional
on all query and coefficient values, these visible shares are
independent uniform vectors. Apply Theorem~\ref{thm:pir} and
Lemma~\ref{lem:sum}. If $|\M|=1$, a party outside the only maximal
coalition can receive the function description and evaluate it alone.
\end{proof}

Theorem~\ref{thm:blocks} likewise gives $2^{O_\A(b)}$ key
length and generation time with $2^{O_\A(n/b)}$ point evaluation.
For $2r+1$ parties, if $p=\binom{2r+1}{r}\le(\log B)/3$ and
$r\ge1$, Theorem~\ref{thm:growing} gives $2^{O(B^2)}$ key length
and generation time with $2^{O(n/B)}$ point evaluation. The holder
layout costs only a polynomial factor in $p$. For example
$r=\floor{(\log\log B)/3}$ eventually qualifies since
$\binom{2r+1}{r}\le2\cdot4^r$.

\pa{Packed output}
For the keys of Corollary~\ref{cor:dpf} chosen using
Theorem~\ref{thm:packed}, a party can output its full vector
in $O_\A(N/\log n)$ word operations with $2^{O_\A(n/\log n)}$
temporary bits. The same total cost suffices to output the XOR
of $q\le2^{c n/\log n}$ independently shared weighted points,
for some constant $c>0$. Each party receives $q$ keys, keeping
the single-point bound per constituent. The joint privacy law
is the product of the individual laws.

Indeed in every tile absorb each holder's known weight shares
in the corresponding left factors. For each virtual server
concatenate the columns of all requests, just as in the first
scan of Theorem~\ref{thm:packed}. Its width bound already counts
all these columns. Supply both thin inputs to the circuit of
Lemma~\ref{lem:thin} and transpose the dense transform to obtain
the sum of the outer products. This costs the same order of
work and the same temporary space. The low address bits remain
word lanes, so each dense result can be added to a complete
output word. Finish all pairs and virtual servers before writing
the tile. With just one maximal coalition the direct holder can
group the $q$ addresses in order, XOR repeated payloads and
write the packed vector within the same bounds.

\pa{Evaluation on many points}
The earlier construction~\cite[Section~6]{Z} gives
$2^{O_{\A,\epsilon}((\log n)^2)}$ key length and generation time
and $O_{\A,\epsilon}(N^\epsilon)$ point evaluation for fixed
$\epsilon>0$. The holder transformation separates its privacy argument from the
algorithm for evaluating a query. Applying it instead to the common
protocol of Sections~\ref{sec:fast}--\ref{sec:linear} gives the following complementary
bound. The two corollaries need not use the same keys.

\begin{corollary}\label{cor:dpffull}
For each fixed $Q^2$ family and $0<\gamma,\tau\le1$, perfect
binary XOR distributed point functions admit polylogarithmic keys
and generation time, $O(N^\gamma)$ single-point time and $O(N)$
word operations to output all $N$ values of one party's function.
The latter algorithm uses $O(N^\tau)$ auxiliary bits. The same key
also evaluates its inner product with an arbitrary binary database
in $O(N^\gamma)$ online time given the polynomial-size linear
preprocessing of that database. The constants may depend on the
family, $\gamma$ and $\tau$.
\end{corollary}
\begin{proof}
Choose a fixed rational $0<\delta<\min(\tau/2,\gamma)$ in the
scan and impose the preprocessed exponent $\gamma$ as well.
Theorem~\ref{thm:bulk} gives the single-point bound, with slack
for the polynomial in $n$. For the inner product a holder computes
the preprocessed reply and applies its local vector of weights.
There are constantly many virtual servers. The privacy and
reconstruction arguments of Corollary~\ref{cor:dpf} apply verbatim.

For the full list use the batching in Theorem~\ref{thm:linear}.
Each holder knows the weight of every answer coordinate it uses.
Multiply this bit into the corresponding $U_\lambda(i)$. In
Lemma~\ref{lem:thin} now supply $Y_{j\lambda}=V_\lambda(j)$ and
$Z_{\lambda i}$ equal to the weighted $U_\lambda(i)$. Compute
the coefficients of $X$ by transposing the $A$ transform. These
coefficients are the desired sums at all addresses in this matrix.
Packing and unpacking the dense side costs $O(2^f)$ per subcube
as before. Add the constantly many contributions and emit values
in address order, reusing the workspace. If there is a single
maximal corruption, the direct holder described above suffices.
\end{proof}

\pa{A broader input}
Let the dealer hold arbitrary binary tables $a_i$ on public alphabets
of sizes $B_i\ge2$, with $n=\max(4,\sum_i\ceil{\log B_i})$ and
$\max_i B_i\le n^C$ for fixed $C$. Under the same corruption
condition we can share
\[
                (z_i)_i\longmapsto\beta\prod_i a_i(z_i)
\]
with the bounds of Corollary~\ref{cor:dpf}, allowing dependence on
$C$. To see this, collect consecutive alphabets until their total
bit length first reaches $\floor{\log n}$ and then start a new
block. There are $O(n/\log n)$ blocks, each of length at most
$(C+1)\log n+1$. Form the product table on each block and share
that table in place of the unit vector in~\eqref{eq:block}, using
the resulting number of blocks in the size bounds (or padding with
constant blocks). Each block table is polynomial in $n$. At exceptional
lengths the finite fallback uses the entire product truth table
as the decoding vector in place of $e_\alpha$. The algebra
uses only its selected bit. The initial shares hide arbitrary tables,
so privacy holds even for descriptions of the identically zero
function. In particular the construction covers conjunctions of
private bit tests.

This consequence still needs $Q^2$. In the two-party model with
either party corrupt, the two allowed singletons cover the parties.
The perfect XOR lower bound of~\cite[Section~6]{Z} already applies
to point functions. The argument here does not solve computational
two-party sharing of private tables from one-way functions.

\clearpage
\section{Conclusion and Open Questions}

One polylogarithmic query supports a scan of the original data,
a faster scan after linear encoding and sublinear retrieval from
a larger table. Assigning each summand to two address parts with
a common owner gives an explicit batch size that stays fixed as
the prescribed online exponent decreases.

Can the communication exponent for a linear-time scan be brought
close to Bogner's two-server exponent? Can the packed scan of
Theorem~\ref{thm:packed} be brought down to $O(N/\log N)$ word
operations without preprocessing? For preprocessing, can one
storage exponent suffice for every positive online exponent?
Finally, can a perfectly private XOR distributed point function
under $Q^2$ be evaluated at one address in polynomial time in
the address length while retaining polylogarithmic keys?

\clearpage
\appendix

\section{First reduce a subset of the original positions}\label{sec:early}

We now prove Theorem~\ref{thm:pir} separately. In these appendices
$b=\floor{\log n}$, $B=\ceil{\log n}$ and $t=\ceil{n/b}$, unless
specified otherwise. Insert each server immediately. Use the least
admissible $M$ of Section~\ref{sec:masks} and apply
Lemma~\ref{lem:absorb} after each raw bit. The first phase in this
appendix runs while $s>t/B$. Then use Section~\ref{sec:late}
on the indexed factors. At the start of the first phase Bob's $s$ factors are still individual bits in a
subsequence of his initial word. Call the bits $u_1,\ldots,u_s$
locally in this section. The old word has slots $g_1,\ldots,g_d$
and product $G$. Use $v_{ji}=b_{ji}+u_jg_i$ from~\eqref{eq:shift}.
We first work with formal, distinct positions. Any coincidences of
bits or masks are imposed after the identities have been proved.

Write $U_J=\prod_{j\in J}u_j$. A Boolean formula $F$ has accuracy $h$
on $s$ positions if
\begin{equation}\label{eq:acc}
 F(u,b+u g^\top)=G U_{[s]}+
          \sum_{J\subseteq[s],\ |J|\le s-h} c_J(g,b)U_J .
\end{equation}
We need to generate one term, reading the old slots in order. The
following version of ordered composition allows the length $d$ to
be much larger than $s$.

\begin{lemma}\label{lem:streamatom}
Fix a polynomial upper bound on $d$ in $n$. For sufficiently large $n$,
$d,h\ge1$ and $h\le t$, accuracy $h$ is possible on
\[
             m(d,h)\le 40h+4\ceil{\log d}
\]
positions. At fixed incoming vector $x$, expand $F(x,v)$ as a sum of
products in old slot order, with at most $d+10h$ factors $v_{ji}$ per
product. A path selecting one summand can be generated with
$O(h+\polylog n)$ bits of state, in addition to access to fixed
public tables constructed in $2^{\polylog n}$ time.
\end{lemma}
\begin{proof}
We use as an input the small-gap lemma of
Zyskind~\cite[Lemma~3.1]{D}. For accuracy $k$ on $D'$ old slots it
uses $32k+4\ceil{\log D'}$ positions. At fixed $x$ it gives a list
of terms over a common binary extension field, each of the form
\[
        c\prod_{i=1}^{D'}\prod_{\ell=1}^{k_i}
                   \left(\sum_j c_{i\ell j}v_{ji}\right),
        \qquad \sum_i k_i\le D'+8k .
\]
Their sum is Boolean. The list and its construction have cost
$2^{O((k+\log(2D'))^3)}$ up to polynomial factors in the field bit
length. A field of polynomial size in the input bounds suffices.

Let $H_0=\ceil{\log(n+2)}^3$. Use this lemma at $k\le H_0$. Construct
tables for all relevant $D',k,x$ in advance of the path summation.
There are only $2^{\polylog n}$ entries in total, including every
choice of $x$ on these short intervals. A path keeps a list index,
a field scalar and indices into the current linear form. It selects
one summand per form while the corresponding old slot is available.
A binary linear projection fixing one applied to the resulting scalar
preserves the sum. One may project each completed leaf separately,
since every leaf formula is Boolean on Boolean inputs.

If $D'=1$ and $k>H_0$, use the multilinear strict majority polynomial
on $2k-1$ variables. Replace a monomial on $J$ by
$\prod_{j\in J}v_{j1}\prod_{j\notin J}u_j$. After substitution the
coefficient missing positions $R$ is $\prod_{j\in R}b_{j1}$ times
the coefficient on $R$ of majority at $g_1\mathbf 1+Z$. For
$|R|<k$ the latter is zero except for the constant $g_1$, by Boolean
inversion on vectors of weight below $k$. A path chooses the monomial
and checks its coefficient in $O(k)$ space by summing over subsets.

Otherwise split the old interval into two halves $A,B$ as equally as
possible. Let $F_{A,0}=0$ and $m_A(0)=0$. For $0\le e<k$ reserve
$\ell_e=\max(m_A(e),m_A(e+1))$ positions for the left child, padding
each of its formulas on the right with the unused incoming bits.
Use length $\max_{e<k}(\ell_e+m_B(k-e))$. On that interval take
\begin{equation}\label{eq:split}
    \sum_{e=0}^{k-1}
       (F_{A,e+1}+F_{A,e})\,F_{B,k-e}\, U_{\rm tail}.
\end{equation}
The right child starts just after $\ell_e$. The tail fills the interval.
This is the two-group case of ordered composition~\cite[Lemma~2.1]{D}.
The left difference misses at least $e$ positions in every monomial,
so errors of the right child miss at least $k$ in the product.
Replacing the right child by its leading term makes every left
formula start at the same point with identical final padding for
each copy. The sum telescopes to the padded $F_{A,k}$ times the
old product of the right child. This proves accuracy.

For either the maximum length or a single generated term, follow a
tree of choices in~\eqref{eq:split}. The sum of child budgets is at
most the parent budget plus one. If $I$ is the number of internal
nodes and $r=\ceil{\log d}$, the sum of budgets at depth $j$ is at
most $h(1+1/H_0)^j$. Every internal node has budget above $H_0$.
Thus $I\le rh(1+1/H_0)^r/H_0$. Total leaf budgets are at most $h+I$.
The total length is bounded by $32(h+I)+4r(I+1)$, which is at most
$40h+4r$ for sufficiently large $n$ since $r=O(\log n)$. The number
of masked factors is at most $d+8(h+I)\le d+10h$.

The length recurrence can be tabulated by increasing old length in
polynomial time. A path visits the left and then the right child.
It stores interval endpoints, budgets and a return address on a stack
of depth $O(\log n)$, with $O(\log n)$ bits per frame. It can discard
a completed leaf before entering the next one. The full incoming vector
and the largest singleton majority choice fit the claimed space.
\end{proof}

\pa{One reduction}
After the terminal tests of Section~\ref{sec:end}, if $s>t/B$
put $h=\floor{s/80}$.
For large $n$,
$40h+4\ceil{\log d}\le s$, so pad the formula on the right.
The term $F(u,v)$ belongs to Bob. To generate it as local words with
choices independent of bit values, use
\[
       \sum_{x\in\F^s} F(x,v)
       \prod_{j:x_j=1}u_j\prod_{j:x_j=0}(1+u_j)
\]
and expand. Keeping $v$ fixed in this expression is intentional.

For each $J$ with $|J|\le s-h$, the correction in~\eqref{eq:acc}
has coefficient
\begin{equation}\label{eq:mobius}
        c_J(g,b)=\sum_{\supp x\subseteq J}F(x,b+xg^\top).
\end{equation}
Indeed this is Boolean inversion and the leading term has full support.
Choose $J,x$ and a term of the lemma. Each selected $v_{ji}$ now
gives either $b_{ji}$ or, when $x_j=1$, $g_i$. Apply
Lemma~\ref{lem:absorb} to each raw bit immediately. The next word
has length at most $2(d+10h)$ and the incoming list is the subsequence
on $J$. All terms carry the coefficient of $H$ from~\eqref{eq:term}.

The reduction uses $O(s+\polylog n)$ bits if one stores the incoming
positions in local order. For a chain of reductions we may also keep
a $t$-bit subset of the original positions per pass, but doing so at
every pass would give an unnecessary factor of $\log\log n$.
Instead store $J$ as a bit vector of length $s$ relative to the
previous list. A request for the $i$th surviving position is answered
by following the ranks of the selected bits back through these
vectors. Keep these vectors available until the insertion ends.
As $h\ge s/160$ in this range, the sum of their lengths is at most
$160t$. Only the last short list needs to be converted into full names.

\section{Evaluating all terms of a record}\label{sec:time}

\subsection{Bounds chosen before sampling}\label{sec:sizes}

Take $D=t$ at the first insertion. In general let $D\ge t$ bound
the initial old length in the current insertion. Define $k_0,k_1$ as the least nonnegative integers with
\[
       160^{k_0}\ge B\,159^{k_0},\qquad
       4^{k_1}\ge n\,3^{k_1}.
\]
After $k_0$ continuing early passes the remaining count is at most $t/B$.
In~\eqref{eq:shrink}, $\ceil{\floor{s/2}/2}\ge(s-1)/4$,
so $s'-1\le(3/4)(s-1)$. Since $t-1<n$, at most $k_1$ continuing
late passes suffice. We use
\[
 k_*=k_0+k_1+3,\qquad L=2^{k_*+4}(D+20t+1).
\]
These parameters use integer comparisons only. In particular
$k_0=O(\log\log n)$ and $k_1=\log n/\log(4/3)+O(1)$.
On continuing paths $d_{i+1}\le2d_i+20t$, so
$d_i\le 2^i(D+20t)$. The number of mask bits used at step $i$
is at most $d_i+10t$. Summing these bounds gives less than $L$.
In particular $L$ is fixed without referring to $M$ or $E_*$, and
$mL<M$ holds for all products of deferred polynomials.
The polynomial bound on $d$ used in Lemma~\ref{lem:streamatom}
now follows, since $k_*=O(\log n)$. In fact $d_i\le L/16$.

To make the size convention uniform, put $r_*=\ceil{\log L}$
and check at every insertion that
\begin{equation}\label{eq:small}
 t/B\ge \max(160,8r_*),\qquad
 (32+4r_*)r_*(1+1/H_0)^{r_*}\le 8H_0 .
\end{equation}
The first inequality gives the required budget for the early
formula and the shrinkage estimate. The second implies both tree
bounds in Lemma~\ref{lem:streamatom}. The client tests integer
inequalities after clearing denominators, without constructing
the servers' tables. Both hold eventually since $r_*=O_p(\log n)$.
For exceptional lengths use empty queries and the whole database
as the first reply, with unit vector $e_z$ and coefficient $e_\alpha$.
All other replies are empty. This convention also gives linear unit
answers for the application to point functions.

Count a coefficient of a locally computable power as one local bit.
A terminal early term uses at most $s+d+10t$ bits before the deferred
factors are expanded. A late Bob term uses at most $2(d+q)+q+1$,
allowing an extra coefficient of $W$ per continuing slot and a final
coefficient per pair. A terminal Alice word uses at most $d$. Expanding
the deferred factors adds at most $2L$ bits. Thus $10L$ bounds the
output length. All possible names of these bits belong to polynomial
lists of coefficients of $U,W,B,C$ or the original dictionaries.
At the next insertion use $D'=10L$ and include those lists in the
appropriate old dictionary. Polynomial bounds compose a fixed number
of times.

\subsection{One pass as a machine reading a word}\label{sec:path}

A path makes summation choices, with multiplicity. A machine
reads bit names and does not inspect their values. Every choice and check below uses
only public data, the fixed record and indices chosen on the path.
If a fixed leaf has a field scalar, perform the binary projection
on its scalar after choosing a term of each form. Discard a zero
projection at that point. This operation is independent of the names'
values. Only the final owner evaluates the emitted local bits.

A pass reads old slot names in order, followed by a distinguished
end marker. It has three operations. On initialization it uses its predicted
summand type and makes the associated summation choices. It emits
any prefix in the prescribed order. On reading a name it can emit zero
or more names. On reading the end marker it verifies its checks, can
emit a suffix and then ends. It retains the current input name and
loop indices until its response to that input is complete. There
are two destinations for emissions within one insertion.
\begin{itemize}
\item Ordinary old slots go to the next pass. An exit passes its
local output directly to the next insertion or to the final server.
\item A deferred polynomial selected in any reduction contributes
coefficient bits directly to the output of the insertion, bypassing
all remaining passes of \emph{that} insertion. We specify the
coefficient check below.
\end{itemize}
Predict the finite description of each pass before the first input.
It contains the old length, the incoming positions or coefficient
indices, the input coefficient index $c_{\rm in}$ and the chosen
summand type. Check the initial data against~\eqref{eq:block} or
the preceding insertion, using $c_{\rm in}=0$ at the start of every
insertion. Later passes compare each predicted description with the
actual preceding output. Keep the promised input index intact and
use a separate running index initialized to it. An early subset is
represented relative to its predecessor. At the change of phase
convert the remaining positions into actual coefficient indices.

Use the priority in Section~\ref{sec:end} at every pass.
In particular a direct exit is forced if $d=0$, even if $s=0$.
There is exactly one direct exit on an empty product. For example,
if $p=3$ and all blocks in~\eqref{eq:block} go to server 3, the
first insertion has $d=s=0$. Counting two exits there would cancel
its unit contribution over $\F$. If neither
terminal test applies, the value of $s$ fixes the phase. The direct
and correction summands of a reduction are genuine additive branches.
On a correction there must be a next pass. On an exit there must be
none. Use fixed binary encodings for choices in a prescribed range,
reject out-of-range encodings and fix all unused bits to zero.
A guessed length is never a free multiplicity.

\pa{Local computation}
An early pass chooses $x$ and, on a correction, $J$ before reading
the first slot. It traverses~\eqref{eq:split} in old order. It reads
every slot, including those used by zero forms, and keeps the current
name while processing its forms. A Bob exit emits expanded indicator
factors first, in increasing position order. Use the order in each
displayed product, with increasing indices within indexed products.
In a Bob pair output send the explicit $W$ coefficient before the
$Y$ coefficient, then send the remaining powers at the end in group
order followed by the tail. The active leaf retains its index and
field arithmetic state. Its table is read-only.

A late pass chooses its summand of~\eqref{eq:major} and initializes
one state of~\eqref{eq:walk} per participating pair. At the next
old slot it expands the current majority basis element. It routes
that name to the selected pairs in increasing order and completes
their outputs for that slot before reading the next one. Only the
survivor set is needed at the next slot, in addition to the pair
states. At the end it requires no stop for each $I$ and exactly
one stop for each $D$. It checks degrees and the list returned
by the groups. An exit with $d>0$ and $s\le1$ verifies its predicted Alice
coordinate against the remaining list, including the empty-list
convention, and forwards the old word.
An exit with $d=0$ emits the incoming product.

When a raw bit occurs, apply Lemma~\ref{lem:absorb} immediately.
Use the current running index for the substitution, record its
new value and emit the selected coefficient bits of $S$ as below,
then the two ordinary slots in the displayed order, omitting
exponent-zero constants. At the end check the final running
index against the next pass's promised input index.

\pa{Coefficient check}
Fix the exit owner and, for a Bob exit, its coordinate $(j,v)$ in
\eqref{eq:finish}. As each deferred polynomial is selected, choose
one monomial occurrence in its local representation $S$ or
$\widehat S$, emit its coefficient bits and add its degrees to two
counters shared by the insertion. For Alice require final totals
$(c,0)$ and for Bob require $(c-v,j)$, in the order $(Z,X)$.
Here $c$ is the \emph{final} exit index. Reject a negative target.
Do not test the accumulated degrees against intervening values
of $c$. For fixed reduction choices the sum of all surviving
monomial choices is exactly the indicated coefficient of the whole
product. This works because each later reduction acts on $GP$ in
\eqref{eq:term}, leaving the earlier $S$ factors multiplicative.
The empty product contributes just when both totals are zero.

\subsection{Composing the machines}

\begin{lemma}\label{lem:path}
For fixed $z,\sigma$ the expansion is generated by a binary branching
computation with $O_p(t)$ bits of live state. Its successful paths
emit the terms, with multiplicity, in the sum over final owners and
client coordinates.
\end{lemma}
\begin{proof}
Choose the number of passes, the predicted data above, and all exit
owners and client coordinates subject to the stated bounds. Check that
each new owner is the old owner for the next insertion. Connect the
machines in order of insertion and then pass number. All edges,
including those for deferred coefficients, go strictly forward.
The terminal server is a sink. Use the following deterministic
order once the summation choices have been fixed.

\begin{enumerate}
\item Initialize machines in reverse order. Immediately deliver
each emitted name to its intended recipient. Finish processing
that name, including all resulting deliveries, before resuming
the sender. The recipient has already been initialized.
\item Feed the names of the original word one by one in block order,
using the same delivery rule. For each subsequent insertion the
stream consists of the preceding insertion's outputs in delivery
order. A direct emission from an earlier pass may interleave with
the last pass's output. This fixes a single ordering for the product.
\item Finish machines in forward order. Give every machine exactly
one end marker, even if it expects zero slots or has already received
its promised count. Reject an excess as soon as it arrives and a
shortfall on the end marker. Process all emissions caused by the
marker before closing the machine. Check the insertion's degree
totals only after its last machine closes. All its possible senders
have then finished.
\end{enumerate}

The end marker is essential. For example, in Lemma~\ref{lem:absorb}
take $e=1$, $i=c=k=j=l=0$ and $r=M-1$. Both new powers have
exponent zero, yet the constant coefficient of $S_{\rho,M-1,0}$
can be nonzero. A promised count of zero permits no ordinary slots
but cannot certify completion of the upstream work.

For correctness, fix a term of one insertion. The summands and
monomial choices determine every emitted name. Reordering these
factors by the schedule preserves their product. The next insertion
identity is valid for every word in this order, also with repetitions.
The projected leaf scalars, lengths, coefficient totals and order
checks are predicates on the completed choices. A failed predicate
discards the entire path, including work already done downstream.
Predicting the results of deterministic computations does not
multiply the path count since exactly one encoding can pass their
checks. Thus for each term of the first insertion we have exactly
the expansion of its output word by the second insertion, and so
on by induction. Conversely every accepting path specifies one such
sequence of summands. This proves equality with multiplicity before
summing over $\F$.

For space, in each early pass the input assignment, subset and
leaf data cost $O(s+\polylog n)$ bits by Lemma~\ref{lem:streamatom}.
All early position vectors are retained as relative subsets.
Looking up one of their elements by rank uses scans and counters.
The sum of their lengths is $O(t)$, and there are $O(\log n)$
passes. The late lists, the current majority choices and the pair
states cost $O((s+1)\log n)$ bits per late pass. Their sum is $O(t)$
since the first late size is at most $t/B$ and the sizes decrease
geometrically. Reject oversized guesses before allocating storage,
using the geometric bounds per pass.

The delivery stack has strictly increasing machine indices. Each
machine can have only one active delivery, and a suspended machine
retains its local state, one current slot name, its output cursor
and a return address. No queue of previously emitted slots is needed.
This adds $O_p(\log^2 n)$ bits. The counters for each insertion
are polynomially bounded, since there are at most $L$ deferred
factors with polynomial degrees. There are only $p-1$ insertions
and $\polylog n=o(t)$ for fixed exponents. This proves the bound
including the predicted data and all suspended machines.
\end{proof}

\begin{lemma}\label{lem:sum}
Each server can evaluate all its coordinates on a unit database in
$2^{O_p(t)}$ bit operations, including construction of all public tables.
\end{lemma}
\begin{proof}
Fix the final owner and coordinate and discard incompatible exits.
On every final output bit multiply the path weight by its value
from that owner's query. This is the only word whose values are
needed. Products at intermediate owners have been transformed
symbolically. The server can compute its dictionary from its own
query in polynomial time.

Each path, including every rejection prefix, has at most $2^{O_p(t)}$ elementary steps.
Indeed the number of passes, tree nodes, input and output slots,
and arithmetic operations on counters per selected term is polynomial
in $n$. Enumerating subsets for a singleton majority costs at most
$2^{O(t)}$. Public tables for basis changes have size and construction
time $2^{O(t)}$, and the small-gap tables cost $2^{\polylog n}$.
For the small-gap tables $k+\log(2D')=O_p(\log^3 n)$, so even
including all $x$ and all lengths costs $2^{O_p(\log^9 n)}$.
Construct the tables from sizes alone and use them read-only.
Their indices fit the respective state bounds. Reject an illegal
length or index before using it as a loop bound. Every loop uses
a bounded counter, and every emission goes strictly downstream.

For an explicit deterministic simulation, expand choices one bit
at a time. Use a clock up to the path bound, padding completed paths
by a unique idle transition and giving rejected paths weight zero.
At time zero the start state has value one. For each transition
from state $a$ to $b$ with label $\lambda$, add
$V_{\rm old}(a)\lambda$ to $V_{\rm new}(b)$, starting each new
layer at zero. By induction each value sums all prefix weights
reaching that state. Even parallel edges are counted separately.
There are at most $2^{O_p(t)}$ states per layer by
Lemma~\ref{lem:path}. A clock, scans of public tables and even
linear scans to locate a state multiply at most a fixed number of
$2^{O_p(t)}$ bounds. This proves the bit cost without a unit-cost
random access assumption. The record $z$ is fixed read-only input
during the simulation. Repeating for the $p^t$ assignments and
polynomially many coordinates preserves the bound.
\end{proof}

\section{Queries, privacy and decoding}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:pir}]
Start with the additive shares in Section~\ref{sec:setup}. For
insertion $j$ prepare the arrays in Section~\ref{sec:masks} for
each potential old owner $i<j$ and incoming server $j$. The
dictionary of $i$ can include its entire earlier local history
and the named functions of that history. The dictionary of $j$
used as incoming bits consists of its initial shares. Use fresh
rows for each pair and round of this local query generation.
All dictionary layouts and lengths are fixed from sizes alone.
The client generates the full transcript before sending one message
to each server.

For any fixed coalition of size at most $p-1$, its original block
shares are jointly uniform. Conditional on complete preceding
histories, a new row with only one visible endpoint is uniform in
the space~\eqref{eq:space} on that endpoint by translation. Here
we consider the transmitted array, before Bob's local adjustment.
If both endpoints are visible, the coalition already knows both
inputs to the translation. It can simulate the pair from one
uniform row. Thus the conditional law of the visible increment
depends only on visible histories. Induction gives identical
transcript distributions for all targets. This argument allows
correlations between dictionaries.

For one insertion the possible client weights on Alice's side are
the $[T^j]W^f$ with $f\le L$. Bob's side uses $[Z^v]U^j$ with
$j\le L$. Both have polynomial size lists. Take a final coordinate
to specify the sequence of owners and one such weight index per
insertion, with coefficient equal to their product. All index ranges
are independent of the target. For fixed $p$ the number of coordinates
is polynomial. The client computes all arrays, powers and coefficients
by polynomial arithmetic and linear algebra on polynomial size
objects. Uniform rows use independent random bits on a basis.

The insertion identities preserve the sum for each term
of~\eqref{eq:block}. Group by final coordinate and owner,
summing over $\sigma$ as well as the expansion choices.
This proves~\eqref{eq:goal} for every random tape.
Lemma~\ref{lem:sum} gives the time for a unit answer. Server $i$
sends $\sum_z D_z A_i(q_i,z)$ for database $D$. One scan with the
unit computation at each record proves the asserted time bound.
\end{proof}

\subsection{An explicit two-server bound}\label{sec:cost}

For two servers, smaller address blocks give a useful estimate of
the cost of the mask arrays. Take $b=\max(1,\floor{(\log n)/16})$.
This still gives $t=O(n/\log n)$ and all arguments above apply.
With $a=17/16$ and $\ell=1+1/\log(4/3)$, the two initial lengths
$m,u$ are at most $n^{a+o(1)}$. Take $D=t$. By
Section~\ref{sec:sizes}, $L\le n^{\ell+o(1)}$, while
$M,Q\le n^{a+\ell+o(1)}$ and $E_*\le n^{a+2\ell+o(1)}$.

There are $O(uE_*^2)$ rows. Each transmitted array has
$O(m^2M^4)$ bits, by summing $(mr+1)(m+1)$ over $0\le r<M^2$
and including the $P_r$. The two downloads together have
$O((u+m)L^2)$ bits by Section~\ref{sec:end}. Thus
\[
 \text{upload}\ \le n^{9a+8\ell+o(1)}=O(n^{37}),\qquad
 \text{download}\ \le n^{a+2\ell+o(1)}=O(n^8).
\]
These are upper bounds for a direct representation. They are
substantially larger than Bogner's $O(n^6\log^4 n)$ total bits.

There is also a direct way to sample the space in~\eqref{eq:space}.
Choose the free $P_r$ independently in increasing order, filling
in every $P_{eM}$ from $P_e$ and fixing $P_0=0$. For each $r$,
every coefficient of each $R_{r,k}$ enters exactly one equation
for one degree of $P_{r+1}$. Leave one bit per equation to be set
by parity and sample all other bits independently. Every possible
$P$ has the same number of completions, so this samples uniformly.

\section{Smaller queries and two tradeoffs}\label{sec:grid}

The number of powers in the unit-step formula need not equal the
number of powers represented in the query. We first compress the
mask arrays, then reuse a row for many powers of $W$. The two
savings multiply.

\begin{theorem}\label{thm:grid}
For two servers the bounds of Theorem~\ref{thm:pir} hold with
$O(n^{29})$ bits of upload and $O(n^8)$ bits of download. A separate
choice gives $O(n^{37})$ upload and $O(n^6)$ download.
More generally, for each fixed $\epsilon>0$ one can obtain
$O_\epsilon(n^{5+\epsilon})$ download with
$n^{O(1+1/\epsilon)}$ upload.
\end{theorem}

\subsection{Packing consecutive coefficients}

Adapt the blocking of~\cite[Section~2.2]{B} to the space
\eqref{eq:space}. Set $M$ to the least power of two strictly
above $2mL$. For each polynomial $P_r$ set
\[
   P_{r,k}=\sum_{i=0}^{m-1} Z^i[Z^{mk+i}]P_r,\qquad 0\le k\le r .
\]
Keep $P_0=0$ and the relation $P_{eM}=P_e(Z^M)$, and replace
the middle constraint by
\[
          \sum_{k=0}^r Z^{mk} R_{r,k}=P_{r+1}.
\]
Bound $\deg R_{r,k}$ by $2m-1$ for $k<r$ and by $m$ for $k=r$.
The last block $P_{r,r}$ is constant. Use $R_{r,k}=U P_{r,k}$
in $V_y$. All translations remain in the required space after adding
$V_0$. The parity sampler works since every degree through $m(r+1)$
is covered and each unknown bit occurs in only one sum for fixed $P$.
The array length is now $O(m M^4)$ bits.

In the definitions of $S,\widehat S$ replace $[Z^k]P_r$ by $P_{r,k}$.
The substitution $\widehat S(Z,U)=S$ still holds, and the inner sum
in~\eqref{eq:tel} now uses shifts $mk$. Subtract $mk$ in place
of $k$ in $c'$. The product degree is at most $2mL<M$.
On Alice's side choose a coefficient of $R$ or one summand in the
convolution $U P_{r,k}$. On Bob's side a choice of $X Z^i$ in
$X P_{r,k}$ increments \emph{both} counters by $(i,1)$. Each
choice still emits at most two bits. No other state bound changes.

\subsection{A grid of exponents}

Use $E_*$ as in Section~\ref{sec:masks} for now. Let $J$ be the
least power of two at least $4E_*/L$. Start a grid at $a=0$ and
move from $a$ to $a+\delta(a)$, where
\[
 \delta(a)=
 \begin{cases}
 1 & a<J,\\
 2^i & 2^i J\le a<2^{i+1}J,\quad i\ge0.
 \end{cases}
\]
Stop listing points beyond $E_*$. Every band begins at a grid
point on the infinite grid and uses multiples of its step size.
Thus the odd part of any positive grid point is below $2J$.
Transmit rows only for odd exponents $f<2J$ through $E_*$ and
degrees $0,\ldots,uf$. For a grid point $a=2^\nu f>0$ put
\[
       X_{\lambda,a}(T)=X_{\lambda,f}(T^{2^\nu}),\qquad
       Y_{\lambda,a}(T)=Y_{\lambda,f}(T^{2^\nu}).
\]
Retain the old values at zero. Frobenius gives
$Y_{\lambda,a}=X_{\lambda,a}+W^a g_\lambda$.
The number of transmitted rows is $O(uJ^2)$. Bob still computes
coefficients of all powers of $W$ through $E_*$ locally.

For any remaining exponent $e$ write $a_e$ for the last grid point
at most $e$. The replacement for~\eqref{eq:walk} is
\begin{equation}\label{eq:grid}
 W^e g_\lambda =
 \sum_{\substack{a\ \mathrm{on\ grid}\\ a+\delta(a)\le e}}
 \big(W^{\delta(a)}X_{\lambda,a}+X_{\lambda,a+\delta(a)}\big)
          W^{e-a-\delta(a)}
       + W^{e-a_e}X_{\lambda,a_e}.
\end{equation}
This sum telescopes. Each parenthesis is unchanged if $Y$ replaces
$X$. A continuing step spends the entire endpoint $a+\delta(a)$
from the current exponent. The last term stops the expansion.

On a correction, write $b_i=a_i+\delta(a_i)$ for the successive
endpoints spent before the stop. The explicit power of $W$ is
bounded by
\[
   \sum_i\delta(a_i)+e-a_e
        \le d+\frac{\sum_i b_i+a_e}{J}
        \le d+\frac{E_*}{J}\le L/16+L/4<L .
\]
Indeed $\delta(a_i)\le1+b_i/J$ and $e-a_e\le a_e/J$,
since a unit step leaves zero residual. Also $\sum_i b_i+e$
equals the original exponent. Thus each correction contributes at
most one low factor. For a Bob term $W^{\delta(a)}=W(T^{\delta(a)})$
contributes a single coefficient choice. The last unspent power has
the same role as in Section~\ref{sec:maps}. The grid scan and the
updated sum of exponents require only $O(\log n)$ bits per group.

For pairs, $J=O(uL)$, so the total upload is
\begin{equation}\label{eq:packedcost}
 O(mM^4 uJ^2)=O(m^5 u^3 L^6).
\end{equation}
With $a=17/16$ and $\ell$ as in Section~\ref{sec:cost}, the exponent
is at most $8a+6\ell+o(1)$, with $8a+6\ell<28.957$.
The download is unchanged. This proves the first bound.

\subsection{More factors per group}\label{sec:arity}

Fix $k\ge2$. For $s\ge k$, group $k$ consecutive factors at a time
and retain the tail. For $2\le s<k$ use pairs. For a complete group
of size $k$ fuse the indices and exponents by
\[
 \prod_{i=0}^{k-1}([T^{j_i}]W^{f_i})
  =[T^{\sum_i Q^i j_i}]W^{\sum_i Q^i f_i},\qquad
 E_*=L\sum_{i=0}^{k-1}Q^i .
\]
There is no carry since $0\le j_i\le uf_i<Q$ and
$\deg W^{f_i}<Q$. Use this $E_*$ in the grid and in the local
coefficient lists. The earlier proof of~\eqref{eq:major} uses only
the group maps, so it applies unchanged. With $q=\floor{s/k}$ it yields
\[
       s'\le s-(k-1)\ceil{q/2},\qquad
       s'-k+1\le\frac{k+1}{2k}(s-k+1).
\]
The second inequality uses $q\ge(s-k+1)/k$. Also $s'\le7s/8$
because $q\ge s/(2k)$. Consequently we may take the late pass cap
to be the least $j$ with $(2k)^j>n(k+1)^j$, plus $k$ for pair
cleanup. The majority occurrence bound remains $d+q-1$ and the
terminal Bob length bound before deferred factors is now
$2(d+q)+q+k-1$ since the tail has at most $k-1$ entries.
This still fits the $10L$ output cap after adding the deferred
factors. The other length and state estimates apply unchanged
for all sufficiently large $n$ at fixed $k$.

Take $b=\max(1,\floor{\eta\log n})$ for fixed rational $\eta>0$
and define
\[
        a=1+\eta,\qquad
        \ell_k=1+\frac{1}{\log(2k/(k+1))}.
\]
With $D=t$ and the original $k_0$ we have $L\le n^{\ell_k+o(1)}$
and $J=O_k((uL)^{k-1})$. The packed cost $O(mM^4uJ^2)$ and
the download formula of Section~\ref{sec:cost} give
\begin{align*}
  \text{upload}&\le n^{(2k+4)a+(2k+2)\ell_k+o(1)},\\
  \text{download}&\le n^{a+2\ell_k+o(1)}.
\end{align*}
For $k=4$ and $\eta=1/64$ the two constant exponents are below
$36.936$ and $5.966$. More generally, with
$\alpha=\log(1+1/k)$, the download exponent before the $o(1)$
term is $5+\eta+2\alpha/(1-\alpha)\le5+\eta+7/k$.
Here $\alpha\le1/(k\ln 2)$ and $1-\alpha\ge\log(4/3)$.
Choose $\eta\le\min(1/16,\epsilon/4)$ and
$k=\max(2,\ceil{16/\epsilon})$. This proves
Theorem~\ref{thm:grid}.

\subsection{Trading communication for server time}\label{sec:trade}

The filtering of positions in the first phase also allows longer
address blocks. This gives a uniform tradeoff even though the mask
indices may now take more than logarithmically many bits.

\begin{theorem}\label{thm:blocks}
For every fixed $p\ge2$ and integer $b$ with
$B\le b$ and $b^2 B\le n$, the model of Theorem~\ref{thm:pir} admits
communication and client time $2^{O_p(b)}$ and server time
$N\,2^{O_p(n/b)}$. The constants are uniform in $b$.
\end{theorem}
\begin{proof}
Use $t=\ceil{n/b}$, ordinary pairs, and the original unit steps.
Increase the early cap to the least $j$ with $160^j\ge n\,159^j$.
Keep $k_1$ as before. Compute $L$ for each insertion using these
caps. Thus $D,L$ are still $n^{O_p(1)}$, independent of dictionary
sizes. Replace the early stopping threshold $t/B$ by
\[
      s_*=\max\{\ceil{t/b},160,8\ceil{\log L}\}.
\]
This ensures the first inequality needed for an early pass in
\eqref{eq:small}. Keep the second test and its finite fallback.
The early cap suffices since $t\le n$ and $s_*\ge1$.

The initial dictionaries have length $t2^b$. Each subsequent one
has size polynomial in the previous sizes and $L$. Their lengths,
all dictionary index ranges, query generation time and number of coordinates
are therefore $2^{O_p(b)}$. The small-gap tables still concern only
polynomially many old slots with the same short leaf budgets. They
do not take the names of those slots as arguments.

A suspended early pass stores one current name, a constant number
of degree or mask indices, its relative subsets and the old
recursion data. Its state is $O_p(s+b+\polylog n)$. In particular
the stack of the interval recursion stores positions and budgets,
not a new copy of the current name in each frame. The initial
block labels are read from $z,\sigma$ by position when needed.
Summing over all early passes costs $O_p(t)$ since the lengths
decrease geometrically, $b\log n\le t$ and $t\ge\sqrt{nB}$.
The late passes cost $O_p(b(s_*+\log n))=O_p(t)$ in total since
$t/b\ge B$. Handling longer names increases the cost of dictionary
lookups and arithmetic by at most a factor $2^{O_p(b)}$.
Scans of the public tables and singleton-majority enumeration
retain the $2^{O_p(t)}$ bound of Lemma~\ref{lem:sum}. Since $b\le t$,
the extra cost and the coordinate loop fit the same bound.
\end{proof}

Taking $b=\floor{\sqrt{n/B}}$ gives communication and client time
$2^{O_p(\sqrt{n/\log n})}$ and overhead per record
$2^{O_p(\sqrt{n\log n})}$. For each fixed $\gamma>0$, a separate
choice $b=\ceil{A B}$ with sufficiently large fixed $A$ gives
polynomial communication and server time
$O_{p,\gamma}(N\,2^{\gamma n/\log n})$. The polynomial degree
depends on $\gamma$. The scan in Section~\ref{sec:bulk} improves this overhead by
combining many addresses. It leaves open a single polynomial
communication protocol with point cost $2^{o(n/\log n)}$.

\subsection{A growing number of servers}\label{sec:growing}

We can keep the exponent in the server bound uniform in the number
of servers by increasing the initial block size. Here the size of
a dictionary, and hence the cost of naming an element, must be
tracked through each insertion.

\begin{theorem}\label{thm:growing}
For $2\le p\le\floor{(\log n)/3}$ there is one-round binary PIR
with perfect privacy against any $p-1$ servers, no preprocessing,
total communication and client time $2^{O(5^p p\log n)}$, and
$N\,2^{O(n/\log n)}$ bit operations per server. The constants
are absolute. In particular, for $p\le\floor{(\log B)/3}$ the
communication and client time are $2^{O(B^2)}$.
\end{theorem}
\begin{proof}
Put $b=pB$, $t=\ceil{n/b}$ and $A=5^p b$. Use the packed masks and
grid with pairs. Take the early cap of Theorem~\ref{thm:blocks},
the usual late cap and an early stopping threshold of $\ceil{t/A}$.
The number of passes per insertion is $O(B)$. With $D=t$ initially
and $D'=10L$ thereafter, the recurrence in Section~\ref{sec:sizes}
gives $\log L=O(pB)=O(b)$ throughout.

The initial dictionary has size $u=t2^b$. Let $m_j\ge u$ bound
the length of every dictionary just before insertion $j$. Choose
a fixed layout including the history and the named local bits needed
at each endpoint. For a pair at this insertion the mask list has
size $O(m_j^5u^3L^6)$ by~\eqref{eq:packedcost}. The old power
coefficients cost $O(m_j M^2)$ and the incoming power coefficients,
including the locally computed ones, cost $O(u E_*^2)$. Both lists
fit the same bound. With at most $p$ new lists at a server, we can use
\[
    m_2=u,\qquad \log m_{j+1}\le 5\log m_j+O(b).
\]
Thus $\log m_j=O(5^{j-2} b)$. The complete transcript has length
$2^{O(A)}$. The logarithm of the number of final coordinates
is at most $O(p\log p+\sum_{j=2}^p(\log m_j+b))=O(A)$.
All lists can be generated using a fixed polynomial amount of work
in their total length, giving the client bound.

For the earlier interval construction the old word lengths can now
grow as $2^{O(B^2)}$. Use $H_0=B^5$. The proof of
Lemma~\ref{lem:streamatom} uses $r=\ceil{\log d}=O(B^2)$, so
$r^2/H_0=o(1)$ and the tree inequalities still hold. There are
$2^{O(B^2)}$ possible lengths. All leaf tables together cost
$2^{O(B^{15})}$, since the imported construction is exponential
in the cube of $H_0+\log(2d)$ and polynomial in the field bit
length. A field of bit length $O(B^2)$ suffices. Length tables can
be generated within the same server time. Use the new $H_0$ in~\eqref{eq:small} and replace $t/B$
in that test by $\ceil{t/A}$. They hold
uniformly for large $n$, since
\[
    A\le n^{(\log 5)/3}O(B^2),\qquad t\ge n/B^2,\qquad
    (\log 5)/3<1.
\]
In particular $AB=o(t)$ and $t/A$ grows faster than any fixed
power of $B$. A failed test uses the same finite fallback.

An active name or coefficient index costs $O(A)$ bits. An early
pass needs only a constant number of these and $O(s+\polylog n)$
other bits. Across the insertion these sum to
$O(t+AB+\polylog n)=O(t)$. Late lists and counters cost
$O(A(\ceil{t/A}+B))=O(t)$ in total. Summing over insertions gives
$O(pt)=O(n/B)$ bits. The assignment loop adds $t\log p=O(pt)$
to the logarithm of time. Dictionary operations, counting loops on indices and short-leaf
tables fit $2^{O(A+\polylog n)}$ time per step. Majority tables cost
$2^{O(t/A+1)}$ and singleton subset scans at most $2^{O(t)}$.
These costs and the coordinate loop all fit $2^{O(n/B)}$ time.
Lemma~\ref{lem:sum} therefore gives the claimed uniform bound.
Finally if $p\le(\log B)/3$, then
$A\le B^{1+(\log 5)/3}\log B=O(B^2)$.
\end{proof}

\section{An elementary first phase for two servers}\label{app:two}

For two servers we can replace Section~\ref{sec:early} and obtain
$N\,2^{o(n)}$ server time without the small-gap lemma.
The initial old length is at most $t$ by~\eqref{eq:block}.

\pa{A group that loses one bit}
Take a group of $h$ original incoming bits $u_\ell$ and write
$A=\prod_\ell u_\ell$. In the field of size $2^h$ choose a binary
basis $\eta_\ell$ and a binary linear map $\pi$ with $\pi(1)=1$.
Let $J=2^h-1$ and $\zeta=\sum_\ell \eta_\ell(1+u_\ell)$.
We give $I,D$ as in Section~\ref{sec:maps} on squarefree monomials.
Set $I(1)=A$. For a nonempty monomial on the subsequence $B$ of
length $a\le J$ take
\begin{equation}\label{eq:one}
 I(B)=\pi\left(\zeta^{J-a}
          \prod_{i\in B}\sum_{\ell=1}^h\eta_\ell v_{\ell i}\right),
 \qquad v_{\ell i}=b_{\ell i}+u_\ell g_i .
\end{equation}
If $a>J$ take $I(B)=0$. As usual $D=I+A\ev_g$.

For $1\le a\le J$ the Boolean degree of $D(B)$ in the $h$ incoming
positions is at most $h-1$. Indeed put
$\rho_i=\sum_\ell\eta_\ell(b_{\ell i}+g_i)$. Each linear form in
the product becomes $\rho_i+\zeta g_i$. The term with no $\rho$
is $(1+A)\prod_{i\in B}g_i$ after projection because
$\zeta^J=1+A$. The degree-$h$ term cancels. A term using $k\ge1$
of the $\rho_i$ contains $\zeta^{J-k}$. The exponent has at most
$h-1$ ones in binary. Each Frobenius power of $\zeta$ is affine
in the bits, proving the assertion including $k=J$.

\pa{A schedule}
Let $R=\floor{\log\floor{\log n}}$ and stop the first phase once
$s\le t/(R+1)$ or after $R$ passes. On pass $i$ starting at zero take
\[
      h_i=12+2i+2\ceil{\log(R+2)},\qquad q=\floor{s/h_i}.
\]
Form $q$ groups of size $h_i$ and leave the tail unchanged.
Use~\eqref{eq:major} with the group maps of~\eqref{eq:one}.
For a selected monomial the total occurrences are at most $d_i+q-1$.
An empty corrected group gives zero. A corrected group of length
between one and $2^{h_i}-1$ keeps only a proper subset of its positions
by Boolean inversion. A longer group keeps its original factors and
emits its selected old slots. In all cases one selected occurrence
produces at most one old bit or raw mask before absorption.
Consequently $d_{i+1}\le2(d_i+q)$ and $d_i\le3t\,2^i$.

There are at most $4t\,2^i/2^{h_i}$ long groups. For large $n$ we
have $q\ge s/(2h_i)$ and
$2^{h_i}\ge32\,2^i(R+1)h_i$. Thus at most $q/4$ groups are long.
At least $q/2$ groups must be corrected in a surviving term, so
at least $q/4$ incoming bits disappear. Hence
\[
 s_{i+1}\le s_i(1-1/(8h_i)).
\]
The sum $\sum_{i<R}1/h_i$ diverges with $R$ by comparison with
the integral of $1/(12+2x+2\ceil{\log(R+2)})$. In either stopping
case the remaining count is $o(t)$.

\pa{State}
The group maps require one counter capped at $2^{h_i}$, an
$h_i$-bit scalar and $O(h_i)$ bits for subset choices per group.
For a short corrected group guess a proper subset and use Boolean
inversion as in~\eqref{eq:mobius}. At each selected slot choose a
summand of the corresponding linear form, accumulating its scalar.
At the end the count determines the power of $\zeta$ and verifies
the chosen case. For a Bob exit use an indicator expansion for the
incoming vector as in Section~\ref{sec:early}, leaving $v$ as Bob's
local bits. For a long corrected group require the counter to reach
its cap. Words for different groups are interleaved in slot order.
Field construction costs $2^{O(h_i)}$ by exhaustive testing.
All early passes together use $O(Rt+\polylog n)=o(n)$ bits.
The later passes use $o(t)\log n+\polylog n=o(n)$ bits.
Keep $L$ since $R\le k_0+1$. Replace~\eqref{eq:small} by
$t\ge 2(R+1)h_{R-1}$, retaining the finite fallback.
Lemma~\ref{lem:sum} now costs $2^{o(n)}$ time per record.

\clearpage
\section{One query for point evaluation and a packed scan}\label{sec:orderedscan}

We sum many unit answers by exploiting the order in which the
point algorithm reads an address. A preliminary reduction on a
suffix lets the server use the original packing of the database.

\begin{theorem}\label{thm:packed}
For each fixed $p\ge2$ there is a protocol with all the guarantees of
Theorem~\ref{thm:pir} and the following additional properties.
Write $v=n/\log n$. The database consists of consecutive bits packed
in address order into words of $\Theta(n)$ bits.
\begin{enumerate}
\item Without preprocessing, a server answers up to $2^{c v}$ independent
requests in one sequential read, using $O_p(N/\log n)$ word
operations and $2^{O_p(v)}$ auxiliary bits, for a constant $c>0$.
\item For every fixed $\tau>0$, a different evaluation of the same queries
allows a batch of $N^\nu$ requests for some $\nu>0$. With $O(N^\tau)$
temporary bits it costs $O(N)$ word operations on the raw database
or $O(N/n)$ on an $O(N)$-bit linear encoding built in $O(N)$ word
operations. Each scan uses one sequential read.
\end{enumerate}
Communication is per request. For $p=2$ total upload and download
can be taken to be $O(n^{24.572})$ and $O(n^{6.523})$ bits, respectively.
For the first batch size the linear encoding can instead be
built in $O_p(N/\log n)$ word operations and scanned in $O_p(N/n)$
with $2^{O_p(v)}$ auxiliary bits.
The first raw scan also takes $Nn^{O_p(1)}$ bit operations.
\end{theorem}

Thus the first count is $O(N/\log\log N)$ word operations.
Reading the packed words alone takes $\Theta(N/\log N)$.
The polynomial-storage option of Theorem~\ref{thm:fast} concerns
a different protocol. We prove the theorem in the next five
subsections.

\subsection{A reduction restricted to low address bits}

Use $b=\Theta(\log n)$, $t=\ceil{n/b}$ and $B=\ceil{\log n}$.
Take the $b$ of Appendix~\ref{sec:early} for general $p$ and the
smaller constant multiple below for two servers. Align the blocks
from the low end, padding with high zeros.
Let a machine word contain $w=2^k=\Theta(n)$ bits, $w\ge n+1$.
The last $k$ address bits specify the lane within this word.
Fix integers $R,C$ in that order and set $f=Ct$. We assume
$k<f<n$, as holds for sufficiently large $n$.

Define the common region to consist of all whole address blocks
among the last $f$ bits but outside the last $k$. Its positions
are independent of the assignment $\sigma$ and of the path.
At each insertion select the incoming positions in this region.
Perform up to $R$ extra early passes of Appendix~\ref{sec:early}
on this subsequence, stopping them once its length is at most $t/B$.
Test the terminal conditions on the \emph{whole} product first.
The other incoming factors multiply every term of the selected
reduction. In a successful Bob term they go directly to Bob.
On a correction keep them unchanged, merging in the surviving
selected positions in original order. Resume the ordinary early
and late passes on the full remaining list.

Indeed one may multiply~\eqref{eq:acc} and~\eqref{eq:mobius}
by the product of the omitted factors. Neither identity requires
consecutive original positions. Use public caps increased to allow
$R$ further passes per insertion, for instance by adding $R$ to
$k_*$ in Appendix~\ref{sec:sizes}. This increases the length bounds
by constant factors for fixed $p,R$. The layouts of the dictionaries
and translations remain public, independently of the selection.
Lemmas~\ref{lem:path} and~\ref{lem:sum} still apply. The extra
subset descriptions use $O_{p,R}(t)$ bits.

\subsection{Which address blocks are read?}\label{sec:reads}

Consider a tile of consecutive addresses with the last $f$ bits free.
We will separate two intervals of the selected whole blocks. All
bits outside these intervals will be fixed when evaluating a term.

Fix an output coordinate and server. After the extra passes of
each insertion guess the surviving selected positions and their
block values. Check the subset against the computed positions.
For an earlier exit use one empty description and handle the
direct reads as below. In subsequent passes of that insertion
use these guessed values for all reads of the surviving selected
positions. Multiply the result by equality indicators for their
true values. Each indicator splits into single-bit tests.
With $\theta=159/160$, at most $\theta^R f/b+t/B$ such blocks
remain per insertion. Including the subset descriptions, the
number of external labels is at most
\begin{equation}\label{eq:extern}
        2^{p\theta^R f+O_p(t)} .
\end{equation}
Here $bt/B=O(t)$. Use a label as a read-only input shared by all
parts of a simulation. It is counted only once.

All remaining reads in the selected region come from at most
$r=1+(p-1)(R+2)$ sequences, each in nondecreasing block order.
One sequence can be interrupted by another.
\begin{enumerate}
\item Use one for the first owner's original word. Predicting
lengths, subsets and $\sigma$ needs no record values.
\item Use one per extra early pass. The two children
in~\eqref{eq:split} use disjoint intervals in order.
Before a small-gap leaf, read its incoming interval into a
buffer in order. It has $O(\log^3 n)$ blocks, so this costs
only $\polylog n$ bits. A large singleton chooses its majority
monomial first and visits the selected names in increasing order.
The monomial coefficient and the summation vector $x$ of
Appendix~\ref{sec:early} are independent of the record.
Thus a leaf can finish without rereading an earlier interval.
\item Reserve two more sequences per insertion. An early exit can
emit the indicator for $x$ and the untouched factors in original
order before its masked factors. A direct terminal exit reads
the remaining positions in order, including the case of reading
one index for a client weight. There is only one exit.
\end{enumerate}
Passing an emitted name to a later machine is a transfer of state.
The recipient needs no second read of the producing block. The
public tables and query dictionaries are independent of the record.
Use all the end checks of Lemma~\ref{lem:path}, even when a
producer emits nothing or a recipient ignores an emission.

\subsection{Separating two intervals of reads}\label{sec:readcut}

We use the observation about simultaneous reads attributed
to Rosenberg by Yao and Rivest~\cite[p.~338]{YR}. In our setting
we need a weighted sum over paths, and the pair of intervals
may depend on the path. Put $h=4r^2+4$. Take $h$ consecutive intervals of the
original blocks in the common region, even if an incoming subsequence
is empty. Give each interval length $l=f/h-O_{p,R}(b+k)$ \emph{bits}, rounding
down to whole blocks. Omit the unused remainder. Give each sequence
a current interval label, initially zero. Immediately before a
read in one of the intervals, update the sequence's label to this
interval if it has changed. Other reads do not change the labels.

\begin{lemma}\label{lem:readcut}
The unit-answer vector on the tile is a sum of at most
$2^{p\theta^R f+O_{p,R}(t)}$ terms, each assigned to a coordinate
and to a pair of distinct intervals. Once bits outside the pair
are fixed, the term has the form $U(i)V(j)$ in the two interval
values. Its two factors can each be computed in $2^{O_{p,R}(t)}$
bit operations given the label of the term and the exterior bits.
The constants in the two $O_{p,R}(t)$ exponents can be fixed
independently of $C$.
\end{lemma}

\begin{proof}
Record the sequence of changes to the interval labels, including
which sequence changes. This trace has length at most $rh$.
The positive labels of two sequences pass through at most $2h-1$
different pairs since each coordinate is nondecreasing. Hence
\[
      \binom r2(2h-1)<\binom h2
\]
bounds the number of distinct unordered pairs present at the
same time. Select the lexicographically first pair never present
together.

At every change take a checkpoint just after updating the label
and \emph{before} reading the value. Include the pending block
index, suspended calls, predictions, partial checks and clock.
Use a canonical initial state and a common accepting sink. Between
consecutive checkpoints, including the first and last segments,
a computation can read from at most one of the two selected
intervals. Indeed a read in an unrepresented interval must first
cause another change.

Enumerate traces and complete checkpoint states. For each segment
sum the weighted paths from its prescribed start until the first
next change, requiring exactly the prescribed change and endpoint.
On the last segment require acceptance with no further change.
Reject inconsistent traces and invalid states. Use the parity
propagation of Lemma~\ref{lem:sum}, including multiplicities of
parallel transitions. The transition weights are the bits emitted
to the final holder and any local projection scalars. The product
of the segment sums is the sum over compatible paths since matching
states allow arbitrary concatenation. Every accepting path gives
one trace and one list of checkpoints, including when a sequence
skips intervals or emits nothing. The external guesses have exactly
one correct assignment. This proves equality after summing.

Put factors reading the first interval on the left, those reading
the second on the right, and constants on the left. Split the
equality indicators in the same way. The pair depends only on the
trace. No label range depends on either interval value.

There are constantly many checkpoints, each with $O_{p,R}(t)$
bits. The clock and state bounds of Lemma~\ref{lem:sum} suffice
for each segment. Combine these costs with~\eqref{eq:extern} and
the polynomial number of reply coordinates. The selected subsequences
each have length at most $t$. For every fixed $C$, the tile length
fits the same address counters once $Ct\le n$. Thus the caps,
table sizes and state allocations can be fixed without $C$.
\end{proof}

\subsection{Packing database bits without a permutation}

Choose $R$ so that $p\theta^R<1/(500h)$. This is possible since
$h=O_p((R+1)^2)$. Next choose $C$ large enough that the term
count is at most $2^{l/100}$ and the cost per factor, including
label generation, is at most $2^{l/100}$ for all sufficiently
large $n$. This follows from Lemma~\ref{lem:readcut} since
$l/t$ tends to $C/h$. Allow $2^{l/200}$ requests in separate
columns, which suffices for $2^{cv}$ for small enough $c>0$.
As in Theorem~\ref{thm:requests}, their joint query laws are products.

For each interval pair apply Lemma~\ref{lem:thin} with
$d=\floor{l/4}$. Use its dimensions $I,J,K'$. The $2^{3l/200}$
columns fit since $\log K'\ge l/48-O(1)$. The row and column
indices of the dense database matrix use consecutive substrings
of the two intervals of lengths $\log I,\log J$. Other bits index
$P=2^f/(IJ)$ instances. As in Theorem~\ref{thm:linear}, apply the
matrix to the right factors and contract each output column with
its own left factor. The per-tile cost outside the dense circuit
and its input is at most
\[
       P(I+J)K'\, 2^{l/100} n^{O_p(1)}+
           2^{6d} n^{O_p(1)}=o(2^f/n).
\]
Indeed $\min(I,J)\ge 2^{5d/6-O(1)}$, $K'\le 2^{d/12}$ and
$6d\le 3f/(2h)$. This pays separately for each lane's factors
and includes generating the circuit and routing the outputs.

The last $k$ bits of the address are always instance bits.
At a fixed matrix entry and fixed remaining instance bits, all
$w$ lanes are therefore already in a single input word. Read the
tile once into memory. Its word index is obtained by inserting the
two substrings into the instance index, with a constant number of
shifts and Boolean operations. The dense input costs $O(2^f/w)$
word operations per pair. The packed circuit costs
\[
               O\big((P/w)dIJ\big)
                  =O(2^f t/n)=O(2^f/\log n)
\]
word operations, since $w$ divides $P$. The bit cost per tile is
$2^f n^{O_p(1)}$. Reuse $2^{O_p(t)}$ bits of workspace. There
are constantly many interval pairs. Summing over tiles, with
zero padding to $2^n$, gives the first scan bound. For its
linear encoding, store the dense transform of each pair in
the same tile order. As in Section~\ref{sec:linearstore},
there are $O(IJ)$ stored bits per instance and $O(IJ)$ gates
outside the dense transform. Packing the latter gates gives
$O(2^f/n)$ word operations per tile, including the thin work.

\pa{A larger batch with the same queries}
For the second scan take $f'=\ceil{\delta n}$ with fixed rational
$0<\delta<\min(1,\tau/2)$. Keep all the extra passes of the
protocol unchanged. In addition track the first $R'$ ordinary
early passes of each insertion in the same way, with $R'$ fixed.
At the end of these passes or on entering the late phase earlier,
guess the remaining incoming positions and values over all blocks.
On an earlier exit use the direct reads. There are at most
$\theta^{R'}t+t/B$ remaining positions per insertion after the
ordinary cutoff. We now use one sequence per extra or tracked
ordinary pass and the same two exit sequences. Thus
$r'=1+(p-1)(R+R'+2)$ suffices. Put $h'=4(r')^2+4$ and
$l'=f'/h'-O_{p,R,R'}(b+k)$. Take the intervals from all whole
address blocks in the last $f'$ bits outside the lane bits.
The extra passes still use the original region defined by $f$.
The proof of Lemma~\ref{lem:readcut}
gives at most $2^{p\theta^{R'} n+O_{p,R,R'}(t)}$ terms and cost
$2^{O_{p,R,R'}(t)}$ per factor. Choose $R'$ so that
$p\theta^{R'}<\delta/(500h')$. Both bounds are then at most
$2^{l'/100}$ eventually. This cutoff changes only the evaluation
of a sum, without changing any transmitted bit.

Now $N^\nu$ requests fit for $\nu=\delta/(300h')$, allowing for
the whole-block rounding. The proof of Theorem~\ref{thm:requests}
applies with $f',l'$ in place of $f,l$. In particular the dense
transform depends on the interval pair and the database alone.
It can be stored using $O(N)$ bits for all pairs. The remaining
transforms have $O(IJ)$ gates per instance. Their packed cost
is $O(N/n)$ and the thin work is $o(N/n)$. Temporary storage is
bounded by $2^{f'}n^{O(1)}=O(N^\tau)$ bits.

\subsection{Two-server communication}\label{sec:degree}

The degree of $H$ grows as masks are used. Choosing one large
coefficient shift from the start makes old slots proliferate
too quickly. We increase the shift in stages, allowing larger
slot exponents when $H$ has small degree. On the incoming side,
we use the \emph{sum} of the exponents to bound how many factors
must be set aside when fusing larger groups.

Take $b=\max(1,\floor{(\log n)/100000})$, $a=1.00001$ and
$L=\ceil{n^{2.761}}$. The dictionary lengths satisfy
$m,u\le n^{a+o(1)}$. Use the early reductions including the
extra passes on the suffix.

\pa{One shift per stage}
The following table specifies seven stages. The end time $z$
means that $\ceil{z\log n}$ late rounds have been completed.
The first stage also includes all early passes. All decimals
in the schedule are exact. The last three columns will certify
the growth bounds.
\[
\begin{array}{cc|c|ccc}
 r&h& z & \lambda & g & a+x(z)\\ \hline
 2&5& .229 & 1.57025 & .6510 &2.1490890\\
 1&2& .745 & 1.61809 & .6943 &2.5073478\\
 3&5&1.110 & 1.81252 & .8580 &2.8205178\\
 2&3&1.324 & 1.83935 & .8792 &3.0086666\\
 3&4&1.551 & 1.92772 & .9469 &3.2236129\\
 4&5&1.673 & 1.96604 & .9753 &3.3425995\\
 1&1&2.090 & 2       & 1     &3.7595995
\end{array}
\]
For a stage $(r,h)$ let $D$ be the least power of two above
$n^{7.524/(r+h)}$. Use shift $M=D^r$ and exponent radix $P=D^h$.
Here $P$ denotes an integer and $P_j$ a mask polynomial.
Allow old slot exponents $1\le e<P$. Put $A=\max MP$ over stages.

Use the packed construction of Appendix~\ref{sec:grid} through
$P_A$, with $R_{j,k}$ for $j<A$. Impose $P_0=0$ and
$P_{2j}(Z)=P_j(Z^2)$ for $1\le 2j\le A$, together with the
packed coefficient sums. Sample the odd-indexed polynomials
freely in their degree ranges, determine the even ones and use
the parity sampler for $R_{j,k}$. All assignments of the $P_j$
have equally many completions. The translating vector $V_y+V_0$
satisfies every constraint. Thus the conditional uniform translation
proof still applies. Each array has $O(m A^2)$ bits.

For each shift, $P_{eM}(Z)=P_e(Z^M)$ since $eM\le A$.
For summand $j$ of~\eqref{eq:tel} write
\[
 eM-1-j=v+Pw,\quad 0\le v<P,\quad 0\le w<M,\qquad
 U^{v+Pw}=U^v(Z)U^w(Z^P).
\]
For a mask on slot $(e,i)$ choose coefficients $j_0,j_1$ of
these powers, emitting the corresponding slots with the zero-power
convention of Lemma~\ref{lem:absorb}. For packed block $k$ keep
\[
       c'=Mi+c-mk-j_0-Pj_1,\qquad 0\le c'<M .
\]
The factor added to $H$ still has degree below $2m$. The use of
$M$ for the coefficient test and $P$ for the second slot is
important.

When changing stages split each surviving old slot once.
In the \emph{new} radix write $e=v+Pw$ and expand over
$j_0+Pj_1=i$. Both digits are below $P$ since each earlier radix
is less than the square of the next one for sufficiently large
$n$. This operation is in stream order and costs no masks.
Keep $H$ and $c$ unchanged. The shifts increase, and we check
below that the cumulative degree of $H$ is always below the
current shift.

\pa{Fusing only factors of bounded exponent}
Use the following cumulative end times for the late rounds. Stop at the first
terminal test of Section~\ref{sec:end}.
\[
\begin{array}{c|c|c}
\text{group size }k&\text{last round}&
                \text{exponent cutoff }F_k\\ \hline
4&\ceil{.1905\log n}&\ceil{n^{.2539}}\\
3&\ceil{.682\log n}&\ceil{n^{.88095}}\\
2&\ceil{2.090\log n}& L
\end{array}
\]
Group consecutive factors in the subsequence with exponent at most
$F_k$. A successful Bob term includes all ungrouped factors.
On a correction keep these factors unchanged, in their original
order after the group outputs. The incoming list of indices
determines the grouping uniquely. Check all predictions as in
Appendix~\ref{sec:path}. If there is no complete group use the
identity with one possible choice.

For each $k$ let $Q_k$ be the least power of two strictly above
$uF_k$. Fuse each group as in Appendix~\ref{sec:arity} with this
radix. Use the common grid of~\eqref{eq:grid} with
\[
 J=4\max_k Q_k^{k-1},\qquad
 E_*=\max_k\left(F_k\sum_{j=0}^{k-1}Q_k^j\right).
\]
All powers through $E_*$ are available locally to Bob. Only
$O(uJ^2)$ rows are sent. For a group of exponents $f_0,\ldots,f_{k-1}$
put $E=\sum_j Q_k^j f_j$. On a correction with $d_g$ selected
old occurrences, the remaining exponent is at most
\[
                d_g+E/J\le d_g+\tfrac14\sum_j f_j .
\]
Indeed each grid step costs at most one plus its spent endpoint
divided by $J$, and the last residual costs at most $a_e/J$.
The spent endpoints plus $a_e$ sum to at most $E$.
This applies the grid estimate separately to each group.

\pa{Length and termination}
Let $d_i,s_i,q_i$ denote the old length, incoming length and
number of groups entering late round $i$, starting at $i=0$.
Write $W_i$ for the sum of the incoming exponents before fusion.
Initially $W_0=s_0\le t/B$. In~\eqref{eq:major} each old position
contributes at most one selected singleton. The disagreement
pairs contribute at most $q_i-1$ extra occurrences in total
when $q_i>0$. Hence the number of new masks is at most $d_i+q_i$.
For the incoming factors the preceding grid estimate and the
unchanged factors give
\[
                      W_{i+1}\le W_i+d_i+q_i.
\]

An old slot has type $j$ if $D^{j-1}\le e<D^j$, $1\le j\le h$.
On using a raw mask it yields at most one child of type at most
$j+r$ if $j+r\le h$, or two children of types at most $h,j+r-h$
otherwise. Indeed the power being split is below $D^{j+r}$.
For example, in stage $(1,2)$ a small slot yields at most one
large slot and a large slot yields at most one of each size.

Give the types nondecreasing positive weights $w_j$ with $w_h=1$.
Put $T(j)=1+((j+r-1)\bmod h)$ and $b_j=[j+r>h]$.
Set $w_j=(w_{T(j)}+b_j)/\lambda$ for $j<h$, following $T$
until reaching $h$. This works since $\gcd(r,h)=1$. In every
row of the table,
\[
  2/5<w_1\le\cdots\le w_h=1,\qquad 1+w_r\le\lambda,\qquad
                  \lambda\le2^g .
\]
These are rational checks by substitution, raising the last
inequality to the power $10000$. Thus the total child weight
is at most $\lambda w_j$ also at $j=h$. Retention satisfies
this bound as well. If $D_i'$ is the total weight, each continuing
late round within a stage gives
\[
                    D_{i+1}'\le\lambda D_i'+2q_i.
\]
There are only six stage changes, each costing at most a factor
five in weight. The $O_R(\log\log n)$ early passes give initial
length and cumulative masks at most $n^{1+o(1)}$ by doubling.
Let $x(0)=1$ and let $x$ be continuous and linear with slope $g$
in each successive stage. Since $q_i\le t$, at time $z$ the
length, cumulative masks and $W_i$ are all at most
$n^{x(z)+o(1)}$. This holds on every continuing prefix, before
assuming termination. The last column gives
\[
                 a+x(z)<7.524r/(r+h)
\]
at each stage end. Thus $2m$ times the cumulative mask count
is below $M$ throughout the stage. Also $x(2.090)<2.761$.
A terminal Bob output needs at most $2(d_i+q_i)+q_i+s_i$
bits in a late round before the at most $2L$ deferred bits.
The $10L$ cap suffices for either owner.

For $k=4,3$ let $H_i$ count the factors above the cutoff. Then
\[
 s_{i+1}\le s_i-(k-1)\ceil{q_i/2}
 \le \rho_k s_i+H_i+k,\qquad
 \rho_k=(k+1)/(2k),\qquad H_i\le W_i/F_k .
\]
The bounds on the exponents of the heavy counts lie strictly
below those of the homogeneous parts of these recurrences,
\begin{align*}
 x(.1905)-.2539&<.87012<y_4=1-.1905\log(8/5),\\
 x(.682)-.88095&<.58265<y_3=y_4-.4915\log(3/2).
\end{align*}
Geometric summation gives lengths at most $n^{y_k+o(1)}$
after the corresponding phases. All remaining factors are eligible
for pairing by $W_i\le L$. Now $s_{i+1}-1\le(3/4)(s_i-1)$ while
$s_i\ge2$, and $y_3-1.408\log(4/3)<-.00105$. Thus the terminal
condition holds by the end of the schedule. The sum of all late
list sizes is $O(t/B)$, since the initial geometric sums cost
$O(t/B)$ and the additive errors cost at most
$n^{.871+o(1)}\log n=o(t/B)$. Each entry still uses $O(\log n)$
bits. All radix changes can use the same stage counters.
The modified machines retain the state and time bounds of
Lemma~\ref{lem:readcut}.

\pa{Uniform bounds}
To apply the finite exception convention of Appendix~\ref{sec:sizes}
require~\eqref{eq:small}, increasing shifts and the stated radix
inequalities. Start at $d=t$, adding $d+10t$ to the cumulative
mask bound and replacing $d$ by $2(d+10t)$ for each of $R+k_0$
early steps. Initialize the late weight bound to this last length,
$W=t$ and $S=\floor{t/B}$. Use $q_i\le t$ and $5/2$ times the
entering weight bound for $d_i$ in the mask and $W$ increments.
Update weight by the displayed recurrence and multiply its bound
by five at each stage change. Check lengths, cumulative masks,
$W\le L$ and the degree bound on each prefix. In phases $4,3$
update
\[
      S\gets\min\{S,\ceil{\rho_k S+\floor{W/F_k}+k}\}
\]
with the entering bound on $W$. In the pair phase use
$S\gets1+\floor{3(S-1)/4}$ for $S\ge2$. Require final $S\le1$.
Use these public envelopes to reject oversized predictions before
allocating lists. Integer comparisons and rational arithmetic
suffice, in polynomial time. The preceding estimates prove that
the checks pass eventually.

\pa{Communication}
Including the input shares, the total lengths are
\[
 O(mu A^2J^2+m+u),\qquad O((u+m)L^2).
\]
Indeed the masks are indexed by the odd grid rows. The client
weights of~\eqref{eq:finish} and the one remaining incoming factor
use only exponents through $L$. We have $A=O(n^{7.524})$ and
\[
 J\le n^{\max\{3(a+.2539),\,2(a+.88095),\,a+2.761\}+o(1)}
    =n^{3.76192+o(1)} .
\]
The upload exponent is at most
$2(a+7.524+3.76192)+o(1)=24.57186+o(1)$ and the download
exponent at most $a+2(2.761)+o(1)=6.52201+o(1)$.
This proves Theorem~\ref{thm:packed}. \hfill$\square$

The fixed group sizes of Theorem~\ref{thm:grid} also work with
the extra early passes, using the original grid and caps increased
by constant factors. In particular $O(n^{37})$ upload still
permits $O(n^6)$ download in both scans.

\subsection{An explicit batch exponent from three address parts}\label{sec:three}

We now obtain an explicit tradeoff between the number of independent
requests and the temporary space. This construction uses larger
dictionaries.

\begin{theorem}\label{thm:wide}
There is an exact one-round two-server PIR protocol with perfect
one-server privacy and polynomial client work in $n$. It uses
$O(n^{157})$ bits of upload and $O(n^{48})$ bits of download per
request. For each fixed $0<\tau\le1$ put
$\nu=\min(\tau/12,1/18)$. With $O(N^\tau)$ auxiliary bits
each server has the following options for the same queries.
\begin{enumerate}
\item Without preprocessing it answers $q\le N^\nu$ independent
requests in $O(N)$ word operations with random access to the
database. For $q\le N^{\tau/18}$ it can instead use a single
sequential read with the same time bound.
\item A binary linear encoding of $O(N)$ bits can be prepared
in $O(N)$ word operations with random access. From this encoding
the server answers $q\le N^\nu$ requests in one sequential read
and $O(N/n)$ word operations.
\end{enumerate}
There is also a four-party binary function sharing scheme private
against one party for the XOR of $q\le N^\nu$ weighted point
functions. Key length and generation time are $q\,n^{O(1)}$.
Each party produces its full domain in $O(N)$ word operations
with $O(N^\tau)$ temporary bits beyond its random-access output.
\end{theorem}

\begin{proof}
Pad the address with high zeros to $3\ceil{n/3}$ bits. Distribute
the bits cyclically from the low end among three equal parts,
maintaining their order within each part. For each part apply
Theorem~\ref{thm:pir} with independent coins. Write
$\delta_i=X_{i,1}+X_{i,2}$ for the equality test on part $i$,
where $X_{i,h}$ is the inner product of server $h$'s unit answer
with its client weights. We have
\[
 \delta_1\delta_2\delta_3=
 \sum_{i<j}\sum_{h=1}^2 X_{i,h}X_{j,h}\delta_k,
 \qquad \{k\}=\{1,2,3\}\setminus\{i,j\}.
\]
Every assignment of three owners has one or three equal pairs.
In each of the six summands use a fresh expansion~\eqref{eq:block}
of $\delta_k$. For a pair of inner coordinates take the generated
old words of $i,j$ in that order, followed by the raw slots of
$k$ assigned to $h$. Insert the other owner's raw slots of $k$
by Appendices~\ref{sec:early}--\ref{sec:assembly}. Bound the old
length by the sum of the two public output caps and $t$. Include
all their possible local names in the old dictionary. Use fresh
outer masks per case. The case, two inner coordinates, final owner
and final weight index specify the reply coordinate. Its client
weight is the product of the two inner weights and the final one.
Sum the raw assignments within this coordinate. All lists are
polynomial, and the conditional translation proof of
Appendix~\ref{sec:assembly} applies unchanged.

\pa{Communication}
Use Section~\ref{sec:degree} for the three inner queries.
Write $L_1=\ceil{n^{2.761}}$ for a common upper bound on their
length parameters. The local names consist of entries of the
received dictionaries, raw slots, and coefficients of local powers.
For the latter one can include all coefficients of $U$ through
exponent $A=O(n^{7.524})$ and of $W$ through
$E_*\le n^{6.52201+o(1)}$, by the bounds on $F_k,Q_k$.
These two lists together have at most $n^{16.04801+o(1)}$ entries.
Emit a deferred product by choosing its coefficients factor by
factor, so it needs no dictionary of products.
Thus at the outer insertion we may take
$m=O(n^{24.572})$, $u\le n^{a+o(1)}$, $a=1.00001$ and
initial length at most $20L_1+O(t)$.
Use the packed pairs of Appendix~\ref{sec:grid}. By
Section~\ref{sec:sizes} the outer parameter satisfies
$L_2\le n^{\xi+o(1)}$ with $\xi=2.761+1/\log(4/3)$.
Equation~\eqref{eq:packedcost} bounds the upload for a case by
$O(m^5u^3L_2^6)$. Its download is
$O(n^{2(6.523)}(m+u)L_2^2)$, including all pairs of inner
coordinates. The dictionaries are shared across these coordinates.
The two exponents satisfy
\[
 5(24.572)+3a+6\xi<157,\qquad
 2(6.523)+24.572+2\xi<48.
\]

\pa{Separation at a single boundary}
Fix the third value (part $k$) and a reply coordinate. Initialize
the outer computation first. Drain the first producer, including
all checks and suspended deliveries, before starting the second.
Even an empty output requires this check. Send the outer end
marker only after both producers and the old raw slots of $k$.
Before the boundary no block of $j$ is needed, and afterwards no
block of $i$ is needed. The outer counters, running checks, raw
assignment, clock and pending actions fit $O(t)$ bits. As in
Lemma~\ref{lem:readcut}, sum over complete boundary states. For
each state multiply the parity of weighted arrivals by the parity
of its accepting continuations. The result is a sum of at most
$2^{O(t)}$ products of a function of $i$ and a function of $j$.
Each entry costs $2^{O(t)}$ bit operations. Here $b=\Theta(\log n)$
and $t=O(n/\log n)$, even with the extra insertion.

\pa{A wider circuit}
We include the wire count, since we need a word bound for all
three orientations. In Lemma~\ref{lem:thin} take
$\alpha=.802$, $m=\ceil{\alpha d}$, $w'=\floor{(d-m)/2}$,
$I=2^m$ and $J=2^{m+\floor{\log\binom d m}-2}$.
Keep only the first greedy map, good for at least a quarter
of the supports. For each such $S$ consider \emph{all}
$B_0=\binom{d-m}{w'}$ vectors of weight $w'$ outside $S$.
Color the weight-$w'$ vectors globally with
$K=2^{\floor{\log(B_0/(4d))}}$ colors so each of these sets sees
all colors. Independent random colors miss any particular
set-color pair with probability at most $\exp(-4d)$, so the
expected number missed is below one. Fix the colors successively
by minimizing this conditional expectation. With $j$ uncolored
vectors left in a set, an unseen color has miss probability
$(1-1/K)^j$. Precompute the numerators with denominator $K^{B_0}$.
Trying every color against every set and color for each vector
costs at most $2^{2d}K^2B_0^2\operatorname{poly}(d)$ bit operations.

For $B$ use one representative per color for each retained middle
index. For $C$ use the global color of the row vector. The two
bijections needed for the restricted trace still hold for each
middle index. Since $\alpha>4/5$, the row sum $W$ in the proof
of Lemma~\ref{lem:thin} is still $O(IJ)$ by the ratio bound.
Number just the retained nodes in each layer. Tensor this circuit's
trilinear decomposition with its copy interchanging $I$ and $J$.
This gives square side $D=IJ$ and inner dimension $K^2$.
Each input transform is applied one axis at a time, with $O(D)$
copies of a base layer at any step. Thus the product has $O(D^2)$
multiplication gates and $O(dD^2)$ wires including the final
transpose. Generate the base lists by the enumeration in
Lemma~\ref{lem:thin}, using arrays of length at most $5^d$ per
layer, then replicate their retained wires. Total generation time
is at most $(2^{6d}+D^2)\operatorname{poly}(d)$ and storage is
$D^2\operatorname{poly}(d)$ bits. In particular no full table
on $25^d$ pairs of symbols is needed.

Write $\mathcal H$ for binary entropy. Then
\[
 \log D=(2\alpha+\mathcal H(\alpha))d-O(\log d),\qquad
 \log K^2=2(1-\alpha)d-O(\log d).
\]
The first leading coefficient is between $2.32$ and $2.323$.
For a required matrix side $s$, choose the first sufficiently
large $d$ with $D\ge s$. Increasing
$d$ by one changes $m$ by zero or one, so the binomial ratios
and $D/s$ are bounded. Consequently generation costs $o(s^3)$,
and $s^{.17}\le K^2\le s^{.18}$ eventually.

The two smaller transforms still cost $O(D^2)$ wires each,
including in reverse. Indeed, repeat the layer sum in
Section~\ref{sec:linearstore}, splitting at $v=.90d$. Up to the
split $(d+1)/(d+1-v)\le10$. Beyond it the factor $d+1$ is
absorbed by a geometric tail since the ratio of successive
summands in $W$ is at most $396/401$. The base maps for $B,C$
therefore have $O(D)$ wires in total. The two smaller maps in
the tensor product apply these in opposite orders along the
two axes, with $O(D)$ copies on either axis.

\pa{Separate replies and space}
Fix a rational constant $\beta$ with
\[
 \nu/.17<\beta<\min(\tau/2,1/3).
\]
Such a choice exists since $1/12<.17/2$ and $1/18<.17/3$.
Put $l=\floor{\beta n}$ and $s=2^l$. Fixing the high bits of
each part leaves the last $3l$ address bits free. These bits
range over a consecutive tile of $s^3$ database positions.
For each of the six cases fix also the low $l$ bits of the
third part. This gives an $s$ by $s$ matrix on the two remaining
parts. Over all tiles there are $O(N/s^2)$ matrices per case,
including padding. The boundary factorization still holds when
the high bits are fixed.

For each matrix concatenate labels for all requests, reply
coordinates and boundary states. The width is at most
$q\,n^{O(1)}2^{O(t)}\le s^{\nu/\beta+o(1)}\le K^2$ eventually.
Use the circuit to multiply the database matrix by the right
factors. Take a separate dot product with each left factor and
add the result to its designated reply, as in
Section~\ref{sec:linear}. Pad with zeros to the circuit dimensions.
The combined enumeration, padding and routing cost on the two
thin sides is at most
\[
 O\big((N/s) K^2 2^{O(t)}\big)=o(N/n).
\]
Generate the circuit once. Since $3\beta<1$, this too costs
$o(N/n)$ word operations.

Pack $w=\Theta(n)$ consecutive third values into each word,
taking $w$ a power of two dividing $s$ for large $n$.
To gather a word from the raw database, first tabulate for each
$l$-bit value its bits spread into positions $0,3,\ldots,3l-3$.
The three shifted table entries give the offset of a database
bit by bitwise OR. This costs constant work per bit and the table
costs $s\,n^{O(1)}$ work and space to prepare. There are
$O(N/(s^2w))$ groups of matrices. The circuits on these groups
take $O((N/(s^2w))dD^2)=O(N)$ word operations. The circuit, one
group, the tables, the query lists and the reply accumulators fit
in $s^2 n^{O(1)}=O(N^\tau)$ bits. The batch uses independent
coins, so the joint privacy claim follows as in
Theorem~\ref{thm:requests}.

For a single sequential read of the original database take
$\nu_0=\tau/18$ and choose $\nu_0/.17<\beta<\tau/3$.
Buffer each tile, process all six cases and then discard it.
The extra $s^3$ bits fit the space budget. All the preceding
estimates hold with $\nu_0$ in place of $\nu$. Neither choice of
matrix size affects the queries.

\pa{One read after linear encoding}
During setup, store the transformed dense input in tile, case,
group and row order. Its $W^2=O(D^2)$ words per group are binary
linear in the database bits. This costs $O(N)$ bits of storage
and at most the raw algorithm's $O(N)$ word operations. The
layout may depend on $\beta$ and is independent of all queries.
Online, compute the transformed right factors of a group, read
the stored words in order and AND them with the corresponding
transformed words. Apply the transposed smaller map to these
products. Only $O(D^2)$ word operations per group remain, for a
total of $O(N/n)$ including the thin work and circuit generation.

\pa{Aggregate outputs}

For function sharing give each server's query to a separate pair
of holders. Split its vector of client weights times the payload
bit between them using independent uniform XOR shares. Each holder
sees a private query and an independent uniform vector. Take
independent keys for the $q$ points, allowing repetitions. Each
holder absorbs its own coefficient shares in the left factors
and concatenates all columns. Apply the same circuit to the two
thin inputs, now producing the dense matrix of aggregate values.
XOR the results for all cases into the output array. The sum of
the four arrays is the desired function by~\eqref{eq:goal}.
This takes the raw algorithm's time and workspace. For
$q\le N^{\tau/18}$ one can also accumulate all six contributions
to one tile before emitting it, writing the output in order.
This use of independent keys differs from
routing points to buckets as in~\cite[Section~4]{BCGI}.
\end{proof}

\clearpage
\section{An explicit batch size for every fixed server count}\label{sec:generalbatch}

How many requests can share a scan when we also want the
polynomial-storage algorithm for the same queries?
Theorem~\ref{thm:requests} gives a positive exponent that depends
on the constants in the interval argument. We now separate two
whole parts of the address before any paired reduction. This gives
the quantitative claim in Theorem~\ref{thm:fast}.

\begin{theorem}\label{thm:allbatches}
Fix $p\ge2$ and $0<\epsilon,\tau\le1$. Put
\[
      r=p+1,\qquad
      \nu=\min\{\,\tau/12,\,1/(6r)\,\},\qquad
      \nu_0=\tau/(6r).
\]
There is a one-round binary PIR protocol satisfying~\eqref{eq:goal}
with perfect privacy against any $p-1$ servers. Upload, download,
client time and randomness are each $n^{O_{p,\epsilon,\tau}(1)}$
per request. For the same query and reply maps, each server has
the following options. Work is for the entire batch.
\[
\begin{array}{lcc}
\text{Input and access}&\text{Requests}&\text{Word operations}\\ \hline
\text{Original bits, random access}& q\le N^\nu & O(N)\\
\text{Original bits, one sequential read}& q\le N^{\nu_0}&O(N)\\
\text{Linear encoding, one sequential read}& q\le N^\nu &O(N/n)
\end{array}
\]
Each scan uses $O(N^\tau)$ auxiliary bits. The linear encoding
takes $O(N)$ bits and $O(N)$ word operations to build by random
access. With separate polynomial preprocessing the server answers
one request in $O(N^\epsilon)$ online time, with the nonadaptive
probes and fixed XOR circuit of Theorem~\ref{thm:fast}.
\end{theorem}

At $\tau=2/3$ the first and third rows give the exponents $1/18$,
$1/24$ and $1/30$ for two, three and four servers respectively.
They hold for every fixed $\epsilon>0$. The queries may depend on
$\epsilon$ and $\tau$. This theorem does not give the communication
degrees of Theorem~\ref{thm:wide}.

\subsection{Two equal owners}

Pad the address at the high end to $r\ceil{n/r}$ bits. Distribute
the bits cyclically from the low end among $r$ parts, in order
within each part. In each part use blocks of a large constant
length $b$ and pad its last block with zeros. These last zeros are
constants in the protocol and add no records to the scan.
Write $t_1=\ceil{\ceil{n/r}/b}$ and $T=rt_1$. Thus $bT=n+O_p(b)$.
Share the block unit vectors independently as in~\eqref{eq:block}.
Use constants $0<\eta_0,\eta_1<1/4$. We will choose $\eta_0$ first,
then $\eta_1$, and finally $b$. Use the finite fallback of
Section~\ref{sec:fast} at small lengths.

\pa{First layer}
Within each part perform just the preliminary visits of
Lemma~\ref{lem:prelim} with length bound $t_1$ and tolerance
$\eta_0$. Call the resulting old word the primary word, even when
empty. Every term has a primary owner and at most one residual
list of length at most $\eta_0 t_1$ at each other owner. A residual
list is a subsequence of that owner's original positions. Expand
the product of the $r$ identities, keeping multiplicities. In each
formal term select the lexicographically first pair of distinct
parts $i<j$ with the same primary owner $h$. Such a pair exists
because $r>p$. This rule partitions all terms, including a term
with three or more parts at the same owner.

Let $V_0$ be the union of all original residual positions. There
are at most $p\eta_0 T$ of them. For each assignment to these
blocks use the assigned indices in the residual lists and multiply
by the indicator that the record agrees on $V_0$. The indicators
sum to one. This fixes names of query entries without exposing
their values. We refer to the parts other than $i,j$ as the
exterior. For the separation argument hold the exterior address
fixed. Its possible values will index matrices in the scan and
are never enumerated as part of a label.

\pa{Second layer}
Concatenate the lists at each owner, using at most $T$ slots per
owner. Start with $h$ as old owner. At $h$ place the primary
word of $i$ first, that of $j$ last and the other lists between
them. At each other owner use part order. All these other lists
now depend on the exterior and the assigned indices only.
Apply the preliminary visits again with length bound $T$ and
tolerance $\eta_1$, visiting the other owners in increasing order.
Lemma~\ref{lem:prelim} uses only the input lengths, the
availability of local bits and the rule for successive visits.
It works for these lists with fresh pad arrays.

Maintain a cut in the old word. Before the cut, each slot may
use part $i$ and exterior data. After the cut, each may use part
$j$ and exterior data. The fixed assignments are available on
both sides. Initially cut just before the word of $j$.
In every pass group the old slots separately on either side
of the cut into consecutive packets of at most $\ceil{8/\eta_1}$
slots, filling all but the last on each side. For $s>\eta_1T$
incoming positions the packet count is at most
$T/\ceil{8/\eta_1}+2\le s/2$ for large $T$, as required.

Each outgoing slot is a plain incoming bit, a packet product,
a pad, or a shifted pad. For a pad of either kind its name uses
the incoming name and a packet of old names. Across the outgoing
word the packets occur in nondecreasing order, with possible
omissions and repetitions, by the disjoint consecutive intervals
in Lemma~\ref{lem:prelim}. The intervening plain bits use only
exterior data and fixed indices. Cut just before the first slot
using a right packet, or at the end if there is none. A direct
replacement of an empty word gives only exterior slots. Thus the
cut persists under every transfer and correction, without
consulting any bit values.

Let $K=O_{p,\eta_0}(1)$ bound the number of original blocks used
by a first-layer name. Each residual list after the second
layer is a subsequence of the list that entered that layer at
its owner. In particular its entries are still first-layer names.
Restrict on their supports outside $V_0$, adding a set $V_1$ of
at most $pK\eta_1T$ blocks. Now all remaining incoming names are
fixed. Each new primary slot has support bounded by
$K'=O_{p,\eta_0,\eta_1}(1)$. Each restriction indicator factors
over individual blocks. Across both layers there are
$2^{O_{p,\eta_0,\eta_1}(T)}$ preliminary terms before restrictions,
since the extra cut is deterministic. The entire structure of a
term, including both sets of restricted blocks, is public.

\subsection{Packing subsequences of the first-layer words}\label{sec:packpaths}

The old dictionary may have a large polynomial degree. The
incoming dictionary needs a degree independent of $\eta_1,b$.
This excludes a direct listing of arbitrary tuples of
$\Theta(\log n)$ names. We use the order of the original positions
inside each name.

Represent a first-layer name by a tree. Internal tags identify
the pass, ordered pair of servers and type of slot. A pad uses
the incoming name and the packet of old names as children.
A packet uses its constituents in order. At each leaf give
the original block number and its index within the share.
The dictionaries of Lemma~\ref{lem:prelim} use only local names,
so no absolute packet number or term identifier is needed.
Depth, arity and the number of shapes depend only on $p,\eta_0$.
Distinguish the part and the type of list in the concatenation.
Let $D_0=O_{p,\eta_0}(1)$, at least one, bound the number of possible
root-to-leaf paths, distinguishing all shape tags and child offsets.

For a fixed path, omit slots where it is absent. Along any
second-layer input list the remaining original block numbers
are nondecreasing. To prove this, start with original lists
in block order. For an incoming leaf use the order of the
selected subsequence. For an old leaf, along a nondecreasing
sequence of packets a fixed offset selects a nondecreasing
sequence of old positions. The assertion follows by induction
through the first-layer passes, even if a packet occurs several
times. The separate path types handle the junctions between
lists. A residual subsequence preserves this order.

Put $w=\ceil{\log n}$ and $a=\floor{w/(D_0 b)}$. Take $n$
large enough that $a\ge w/(2D_0 b)$. Divide the block numbers
into windows of $w$ positions. In each residual list build
consecutive groups greedily. Start a new group if its length
would exceed $a$ or if a path present in the current group
would change windows. Each cut of the latter type can be
charged to the change between two consecutive appearances
of one path. There are at most $D_0\ceil{T/w}$ such changes.
Every other completed group is full. Thus a list of length
$s\le\eta_1T$ has at most
\begin{equation}\label{eq:groupcount}
  1+D_0\ceil{T/w}+s/a
  =O_{p,\eta_0}\big(1+(1/b+\eta_1)n/\log n\big)
\end{equation}
groups.

Use the product of a group as one incoming bit. Specify its
length and sequence of shapes in $O_{p,\eta_0}(w)$ bits.
For each path specify at most one window and, at its $l$
appearances, a weakly increasing list of offsets in that window.
Adding $0,\ldots,l-1$ makes the offsets strictly increasing,
so the list costs at most $w+l$ bits by a subset encoding.
All leaf indices together cost at most $D_0ab\le w$ bits.
Thus one dictionary of size $n^{O_{p,\eta_0}(1)}$ suffices.
Enumerate strings of this bounded length, taking invalid strings
to a constant. At every actual occurrence of a block use its
assigned index, also when it occurs several times. Each incoming
owner evaluates these products using its own first-layer history.
No pad of the second layer is part of this dictionary.

\subsection{A common answer for preprocessing and scans}

Insert the grouped residual lists in server order by
Sections~\ref{sec:batch}--\ref{sec:store}. Use $T$ for the initial
word bound and~\eqref{eq:groupcount} for $s_0$. All the hypotheses
of Lemma~\ref{lem:forest} hold. In particular the remaining
incoming indices are fixed and each starting old name is a
function of at most $K'$ blocks. The word lengths have polynomial
degree depending only on $p$. In the count of patterns the
incoming size $u$ can now have degree depending on $p,\eta_0$,
so the per-pair terms cost $O_{p,\eta_0}(\log n)$ bits. The old
dictionary, whose degree may depend on all the constants,
enters only a bounded number of tests per pass. All its other
indices are summed within the tables of Lemma~\ref{lem:forest}.

After the binary field reduction each label gives a product of
$O(T)$ Boolean functions, each on the support of one starting
old name, times the restriction indicators. No operation has
combined the supports of two such names. Thus on fixing the
exterior each product separates across $i,j$. The label fixes
the pair, responding server and reply coordinate. The client
sends no labels. Use the sequence of weight indices and endpoint
tags of Section~\ref{sec:store}, starting with the owner after the
second layer. Both preliminary layers are unweighted. The full
list of potential sequences has polynomial length.

The client prepares fresh pad families for each part, stage and
possible ordered pair of owners, sharing each such family across
the terms at that stage. Include all eligible earlier local names.
There are a constant number of families and the dictionaries
grow polynomially in a constant number of enlargements. Apply
the conditional simulation of Section~\ref{sec:setup} to each
family, including unused ones. Each endpoint's input is determined
by its own preceding history. This gives joint privacy for any
$p-1$ queries, and independent repetitions give joint privacy
across the batch. The preliminary identities, the partition by
owner pair and the unique agreeing assignments on $V_0,V_1$
reduce correctness to Section~\ref{sec:store}.

Including polynomial work per label and all reply coordinates,
the logarithm of the enumeration cost is bounded above by
\begin{align*}
 &p(\eta_0+K\eta_1)bT + O_{p,\eta_0,\eta_1}(T)\\
 &\hspace{12mm}{}+O_{p,\eta_0}\big((1/b+\eta_1)n\big)
          +O_{p,\eta_0,\eta_1,b}(\log^2 n).
\end{align*}
The first line counts the restrictions, preliminary terms and
field reduction. The second follows from~\eqref{eq:forestcost}
and~\eqref{eq:groupcount}. Given any $\gamma>0$, choose $\eta_0$
small, then $\eta_1$ small with $K$ and the constant in the third
term fixed. Finally choose $b$ large. Since $T/n$ tends to $1/b$,
the cost is at most $N^\gamma$ with slack for large $n$.

For polynomial preprocessing use~\eqref{eq:fasttable} with
$V=V_0\cup V_1$. The truth-table arguments take
$O(T2^{bK'})=O_{p,\eta_0,\eta_1,b}(n)$ bits. The same address
generation and XOR circuit therefore give the online bound when
$\gamma<\epsilon$. To prepare scan inputs the server can instead
evaluate a single label at given argument values in polynomial
time in $n$ using the same tables of local functions. A separate
sum over all labels inside each such evaluation would lose the
bound.

\subsection{Routing the batch through the circuit}\label{sec:batchroute}

Choose rational constants satisfying
\[
 \nu/.17<\beta<\min(\tau/2,1/r),\qquad
 \nu_0/.17<\beta_0<\tau/r.
\]
These intervals are nonempty since $1/6<.17$. Choose $\gamma$
strictly between zero and the minimum of
$\epsilon,\ .17\beta-\nu,\ .17\beta_0-\nu_0,\ \beta_0/10$.
Use the preceding construction once for this $\gamma$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:allbatches}]
Use the square circuit constructed in the proof of
Theorem~\ref{thm:wide} with side $s=2^{\floor{\beta n}}$.
Its padded side is $\Theta(s)$ and its width lies between
$s^{.17}$ and $s^{.18}$. It has $O(s^2\log s)$ wires,
$O(s^2)$ on the two thin maps together, and generation time
$o(s^3)$. Freeing the low $\floor{\beta n}$ bits in each part
gives a contiguous tile of $s^r$ positions. For each chosen
pair fix the other $r-2$ values in the tile. This gives one
$s$ by $s$ database matrix and $O(N/s^2)$ such matrices in all
tiles for that pair. There are constantly many pairs.

Give each label of each request a column for the corresponding
pair. On the matrix, write its contribution to a unit answer
as $U(i')V(j')$ on the two free values. Place any scalar on the
left and split the agreement indicators bit by bit. Every exterior
value is known at this step. The column count is bounded by
$N^{\nu+\gamma}<s^{.17}$ for sufficiently large $n$. Pad unused
columns and matrix entries with zeros. Multiply the database
matrix by the right factors and contract each output column with
its own left factor. Accumulate into its designated request and
coordinate. As in Theorem~\ref{thm:wide}, enumeration, evaluation
of all factors, packing of the thin sides and routing together
cost at most
\[
          O\big((N/s)s^{.18} n^{O(1)}\big)=o(N/n).
\]
For instance, one can enumerate the public labels once per
argument value and request, using the bound $N^\gamma$ including
enumeration. Circuit generation also costs $o(N/n)$ since
$\beta<1/r\le1/3$.

Use a power-of-two word length of order $n$, dividing $s$ for
large $n$. Pack that many matrix instances at a time using any
one exterior part, which exists since $r\ge3$. To gather the
raw bits, tabulate each value with its bits spread at stride
$r$ in $s\,n^{O(1)}$ time and space. The tile offset is the
bitwise OR of $r$ shifted entries. The gather costs $O(N)$ word
operations. The circuit costs
$O((N/(s^2n))s^2\log s)=O(N)$ operations on packed words. One
group, the circuit, the tables, queries and reply accumulators
fit in $s^2n^{O(1)}=O(N^\tau)$ bits by $2\beta<\tau$.
For the linear encoding, store the transformed dense side in
tile, pair, group and circuit row order. Its $O(s^2)$ words per
group take $O(N)$ bits in total, produced within the raw work
bound. With this stream the two thin maps and row products take
$O(s^2)$ operations per group. This proves the encoded bound,
including all work outside the circuit.

For a single sequential read of the original bits replace
$\beta,\nu$ by $\beta_0,\nu_0$ throughout. Buffer a tile and
finish all its pairs before advancing. The extra $s^r$ bits fit
because $r\beta_0<\tau$. For one request this also gives the
quasilinear bit algorithm of Theorem~\ref{thm:fast}. Indeed
$\gamma<\beta_0/10$ permits the rectangular multiplication in
Section~\ref{sec:bulk} on the two thin inputs to form all unit
answers in each matrix, separately for each coordinate. Generating
and sorting by tile address and taking the inner products then
cost $Nn^{O(1)}$ bit operations. The choices of access order and
matrix size leave the query, reply and decoder unchanged.
\end{proof}

\subsection{The same batch sizes with fast evaluation at one address}

\begin{theorem}\label{thm:allpoint}
There is a second choice of queries with the three scan bounds
of Theorem~\ref{thm:allbatches} and unit-answer time
$2^{O_{p,\tau}(n/\log n)}$ bit operations. It has the same
correctness and privacy, with per-request communication and client
resources $n^{O_{p,\tau}(1)}$. This assertion omits the
polynomial-storage guarantee.
\end{theorem}

\begin{proof}
Keep the first layer and the rule selecting $i,j,h$. Now take
$b=\floor{\log n}$, so $T=O_p(n/\log n)$. Lemma~\ref{lem:prelim}
still applies. The initial alphabet has size at most $T2^b$ per
server, and its enlargement uses only constantly many steps with
constant packet lengths. For fixed $\eta_0$ an entire first-layer
description uses $O_{p,\eta_0}(T)$ bits. In particular the budgets
in each pass can be given in unary, since they sum to at most the
incoming length. The remaining choices are subsets, decisions at
individual positions, and bounded tags. None of these choices
needs the values of the record. Given the description, one can
regenerate the name at a requested position by tracing its
bounded tree back to the relevant blocks. This takes polynomial
time and at most $O_{p,\eta_0}(T)$ bits of state, using repeated
scans of the description to find the constituent positions.

Concatenate as before. Instead of the second preliminary layer,
start at $h$ and insert each other owner's list completely using
Appendices~\ref{sec:early}--\ref{sec:assembly} with $T$ in place
of $t$. Use fresh arrays for all possible pairs at each insertion.
Its incoming dictionary consists of first-layer bits computed at
that endpoint. Each incoming list has at most $T$ positions.
The old input length bound starts at $T$ and remains polynomial
after the constant number of insertions. In particular
Lemma~\ref{lem:streamatom} allows the entire preceding output as
input. The early relative subsets refer to the concatenated
incoming list, and tracing a surviving position calls the
regeneration procedure above. The late lists have room for full
names. Specify the starting owner, sequence of endpoints and
weight indices as in Section~\ref{sec:assembly}. The same
conditional translation and decoding proofs apply.

At a single address use its actual values, without enumerating
any assignments to $V_0$. For every first-layer description
apply Lemmas~\ref{lem:path} and~\ref{lem:sum}. The description
can be kept read-only and the complete lists of names need
never be stored in a machine state. The number of descriptions
and the cost for each are both $2^{O_{p,\eta_0}(T)}$.

For a scan only, enumerate assignments to $V_0$ and multiply by
the agreement indicators. This ensures that all incoming names
can be regenerated using exterior values and assigned indices
only. In the initial old word the block of slots for $i$ comes
first and that for $j$ last. Initialize the machines and feed
the first block of slots. Record a unique boundary just after its
last delivery has finished and before feeding any other slot.
If the block is empty use the boundary after initialization.
Continue with the exterior slots and those of $j$, then supply
the end marker and drain all machines, even for a direct exit.
The schedule of Lemma~\ref{lem:path} reads the initial old
word once. Any partially processed product, counter or pending
check belongs to the state. The regeneration procedure for an
individual initial slot consults only its own part. In particular
no subsequent lookup of an incoming name needs an unassigned
value of part $i$.

For a fixed exterior, first-layer description, assignment and
coordinate, sum prefix weights reaching each boundary state and
suffix weights accepting from that state. Include the clock and
all machine data as in Lemma~\ref{lem:readcut}. The first sum
depends only on $i$ and the second only on $j$. Multiply by the
appropriate factors of the agreement indicators. Summing the
products over states counts every accepting path once. This
gives at most
\[
              2^{p\eta_0 bT+O_{p,\eta_0}(T)}
\]
columns per request including the descriptions and coordinates,
each with factor cost $2^{O_{p,\eta_0}(T)}$. Choose $\eta_0$ so
$p\eta_0$ is strictly below both $.17\beta-\nu$ and
$.17\beta_0-\nu_0$ of Section~\ref{sec:batchroute}. Since
$T=o(n)$, the columns fit and the extra factor cost is $N^{o(1)}$.
The thin work remains $o(N/n)$ and the state tables fit within the
strict workspace inequalities. The circuit and tile arguments
give the three bounds.
\end{proof}

\subsection{An aggregate with three holders}

\begin{corollary}\label{cor:threeholders}
Three holders with perfect privacy against one can share the XOR
of $q\le N^{1/24}$ weighted point functions using
$q\,n^{O(1)}$ key bits and generation time. Each holder produces
its full vector in $O(N)$ word operations and $O(N^{2/3})$
temporary bits beyond its random-access output. One choice of
keys also permits point evaluation of each constituent in
$2^{O(n/\log n)}$ bit operations. A second choice instead permits
a linear query against a polynomially preprocessed database in
$O(N^\epsilon)$ online time per constituent, for any prescribed
fixed $\epsilon>0$.
\end{corollary}
\begin{proof}
Use the three virtual servers of Corollary~\ref{cor:dpf}, one
for each maximal singleton corruption, with $\tau=2/3$.
Give each query to the two complementary holders. For each
constituent and virtual server independently split its
payload-scaled client vector into two uniform additive shares
subject to their sum. Each holder misses its own virtual query
and sees one uniform vector for each query it holds. The same
privacy proof works with repeated targets and zero payloads.

Use Theorem~\ref{thm:allpoint} for the first choice and
Theorem~\ref{thm:allbatches} for the second. In each matrix of
Section~\ref{sec:batchroute}, absorb each local coefficient
share into the corresponding left factor. Apply the two thin
transforms and the transpose of the dense transform. This is
the third orientation of the circuit in Theorem~\ref{thm:wide}.
The dense coefficients sum all the constituent columns. XOR them
into the output array at the same addresses as in the raw gather.
Processing the constantly many virtual servers separately costs
only a constant factor. The sum over holders gives the claimed
function by~\eqref{eq:goal}. The single-constituent claims follow
by applying the holder's coefficient shares to the unit answer
or preprocessed reply, respectively.
\end{proof}

More generally the same proof works for a fixed $Q^2$ family with
$p=|\M|\ge2$, $q\le N^\nu$ and temporary space $O(N^\tau)$
beyond the output. For $q\le N^{\nu_0}$ one may accumulate and
emit the tiles in order. With one maximal set the direct holder
of Corollary~\ref{cor:dpf} suffices. The four-holder construction
of Theorem~\ref{thm:wide} permits the larger exponent $1/18$ at
$\tau=2/3$ for privacy against one.

\section{Formal verification}\label{app:lean}

The accompanying Lean files use Lean 4.37.1 and import only
\texttt{Std}. The following statements have been checked.

\pa{Simultaneous coefficient extraction}
In \texttt{Batch.lean}, \texttt{Batch.batchCoeff} proves the
coefficient equality used in Lemma~\ref{lem:batch}. A factor is a
finite list of integer degrees, with repetitions counted modulo two.
The input coefficient function $H$ is Boolean and supported on
$[0,T]$. For $R,T\ge0$, every listed degree is at least $-R$ and
is either less than $-T$, zero or at least $M$. If the number of
factors is $s$ and $M>T+sR$, convolution at any $0\le c\le T$
equals $H(c)$ times the product of the constant coefficients.
Take $R=R_0$ and $T=T_0$. The derivation of this support condition
by truncating the telescoping identity is a written proof.

\pa{Restricted tensor}
In \texttt{Tensor.lean}, \texttt{Thin.localWeight} checks the
five-row expansion against the six trace terms for one coordinate.
\texttt{Thin.restrictedTensor} proves equality of their binary
coefficients on every list of monomial indices with the two weight
equalities of Lemma~\ref{lem:thin}. The proof combines the two
weights by doubling the middle-index weight and adding the outer
weight. The equality is for all tensor lengths. The embeddings of
dense inputs, gate counts, uniform circuit generation and word
packing are outside this theorem.

\pa{Factoring paths and sharing weights}
In \texttt{Cut.lean}, \texttt{Cut.pairIdentity} proves the identity
for three pairs of bits in Theorem~\ref{thm:wide} and
\texttt{Cut.share} proves the one-bit cancellation for split
weights. \texttt{Cut.handoff} expresses the parity of products of
two finite path lists per state as a binary dot product.
\texttt{Cut.concatenate} concatenates lists of dot products.
\texttt{Cut.stream} allows arbitrary weighted arrivals, including
repeated states, provided the state list has no duplicates and
covers every arrival. Continuations must depend only on the
boundary state for fixed suffix data.
\texttt{Cut.checkpoints} proves the dot product formula for
any finite list of labels. For each label it assumes a list
of segments with arbitrary finite lists of path weights, each
depending on only one of the two interval values. It counts
all concatenations, including parallel paths. The proof that machine
states have this property, the selection of checkpoints and
the bound on their number are mathematical arguments.

\pa{Repeated owners and ordered subsequences}
The following results in \texttt{Batches.lean} use namespace
\texttt{PrivateBatches}. Theorem \texttt{matchingPair} gives
two increasing indices with equal images for any function from
$p+1$ indices to $p$ owners. It uses the length bound for a
duplicate-free list contained in another list, in the form
\texttt{List.Nodup.length\_le\_of\_subset}.
Theorem \texttt{inherited} proves that a partially defined
nondecreasing path stays ordered under nondecreasing packet
starts, a fixed offset and arbitrary omissions.
Theorem \texttt{transitionBound} bounds changes along a
nondecreasing list of nonnegative window indices by its final
index. Theorem \texttt{encode} verifies strict order, range and
decoding for the offset encoding. Theorem \texttt{groupCount}
gives the arithmetic bound of~\eqref{eq:groupcount} assuming
the stated charges to full groups and changes. Theorem
\texttt{slack} checks the strict rational margin between $1/6$
and $.17$ after scaling by a positive integer. The identification
of the paths and charges with the preliminary protocol is a
written argument.

\pa{Earlier results}
We rechecked three files from~\cite{D}.
\texttt{Coalition.identicalLaw} in \texttt{Privacy.lean} assumes equal
initial visible laws and a finite list of binary pad steps. Each
step satisfies the visible-update rule and its shift is known if
both endpoints are visible. It gives equal final counts for every
nonnegative integer-valued test. For an array mask the pad steps
are coordinates on a fixed basis of its binary linear space.
\texttt{Slots.exactContraction} in \texttt{Contraction.lean} proves
that weighted edges and forks give the expanded sum under the
distributivity, associativity of addition and zero laws specified
by \texttt{Slots.Ops}. A joint child tuple can be the edge output
with its projections supplied to the branches of a fork.
\texttt{Lookup.retrieve} in \texttt{Lookup.lean} assumes a
duplicate-free list containing the target and the pointwise
decoding identity for the weighted kernels, and proves recovery
from the table entries.

These abstract statements do not formalize the translation from
the protocol into the respective representations. The choices of
patterns, the forest and interval arguments, the complete privacy
and correctness proofs and the asymptotic estimates rely on the
mathematical arguments in the text.

\end{document}